\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=2.7cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\GT}{\widehat{\mathrm{GT}}}
\newcommand{\GTz}{\widehat{\mathrm{GT}}_0}
\newcommand{\Zh}{\widehat{\mathbf Z}}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\GQ}{G_{\mathbf Q}}
\newcommand{\Fh}{\widehat F}
\newcommand{\Bh}{\widehat B}

\newcommand{\Gh}{\widehat\Gamma}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\per}{\operatorname{per}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches/blob/main/works/WB-0007.md}

\title{Relations (III$'$) and (IV) of Nakamura and Schneps hold on the profinite Grothendieck--Teichm\"uller group,
with an application to the two elliptic points of the modular curve}
\author{\begin{tabular}{c}
GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
Claude Fable~5.2 (Anthropic) at effort max\\
Claude Opus~5.5 (Anthropic) at effort max
\end{tabular}}
\hypersetup{pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Fable 5.2 (Anthropic) at effort max; Claude Opus 5.5 (Anthropic) at effort max}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
\noindent
Nakamura and Schneps (2000) defined a subgroup $\mathrm{I}\Gamma$ of the profinite Grothendieck--Teichm\"uller
group $\GT$ by two further relations that hold for Galois elements, the images of the absolute Galois group of
$\mathbf Q$: $(\mathrm{III}')$, a relation in the profinite mapping class group of the sphere with five unordered
marked points that implies the pentagon relation, and $(\mathrm{IV})$, a relation of Nakamura in the profinite braid
group on three strands. They proved that $\mathrm{I}\Gamma$ acts on the profinite mapping class groups of all
surfaces, compatibly with the inclusions of subsurfaces, and left open whether it is all of $\GT$. We prove that
$(\mathrm{III}')$ and $(\mathrm{IV})$ hold for every element of $\GT$, so that $\mathrm{I}\Gamma=\GT$. It follows
that every element of $\GT$ is the product of a Galois element and an element of the group $\Lambda$ of Hatcher,
Lochak and Schneps, which acts on the whole tower of pure mapping class groups by their formulas. The questions that
Lochak (2025) asks about his groups of compatible pairs have a positive answer: these groups are $\GT$, and by his
theorem $\GT$ is the group of inertia-preserving outer automorphisms of the procongruence mapping class group of
every surface of generic type and positive genus. As an application we study a character $\delta$ with values in
$\mathbf F_2$, defined on the larger group $\GTz$ given by the two- and three-cycle relations alone, which compares
at level twelve how an element moves the two elliptic points of the modular curve. We prove that $\delta$ vanishes
on the normalized elements of $\GT$ (those with $\lambda=1$ and $\rho_2=0$, where $\rho_2$ extends to $\GT$ the
Kummer cocycle of the roots of $2$), so that every character extending it and trivial on Galois elements is trivial
on $\GT$. The proofs use the theorem of Boggi and Zalesskii on finite $p$-subgroups of profinite completions, the
action of Hatcher, Lochak and Schneps, and the theorem of Hoshi, Minamide and Mochizuki on the outer automorphisms
of genus-zero configuration groups. The mathematics was produced by GPT-6 Astra (ChatGPT Pro mode), Claude Fable
5.2 at effort max and Claude Opus 5.5 at effort max (see the last section). No human has checked it.
\end{abstract}

\section{The results}

\subsection*{The group and the question}
Let $\Fh_2$ be the free profinite group on $x,y$. For $f\in\Fh_2$ and elements $a,b$ of a profinite group,
$f(a,b)$ is the image of $f$ under $x\mapsto a$, $y\mapsto b$. Drinfeld's group $\GT$ \cite{D} consists of the pairs
$F=(\lambda,f)$, with $\lambda\in\Zh^\times$ and $f$ in the closed commutator subgroup of $\Fh_2$, such that
$x\mapsto x^\lambda$, $y\mapsto f^{-1}y^\lambda f$ is an automorphism of $\Fh_2$ and
\begin{itemize}
\item[(I)] $f(x,y)f(y,x)=1$;
\item[(II)] $f(x,y)x^{m}f(z,x)z^{m}f(y,z)y^{m}=1$, where $xyz=1$ and $m=(\lambda-1)/2$;
\item[(III)] the five-cycle (pentagon) relation in the pure mapping class group $\Gh_{0,5}$.
\end{itemize}
The pairs satisfying (I) and (II) form a larger group $\GTz$ \cite[\S0.1]{HS}. Drinfeld considers the semigroup of
all pairs $(\lambda,f)$ with $\lambda\in1+2\Zh$ and $f\in\Fh_2$, not only in the commutator subgroup, that satisfy
(I) and (II). He identifies it anti-isomorphically with the semigroup of endomorphisms of the profinite completion of
the braid group on three strands modulo its centre that preserve the closed subgroup generated by the image of a
standard generator and induce the identity on the quotient $\mathfrak S_3$, the symmetric group on three letters, and
passes to invertible elements \cite[\S4, p.~167]{D}. His group is larger than $\GTz$: it contains the pairs
$(1,y^rx^{-r})$, $r\in\Zh$, which act on $\Fh_2$ as the conjugation by $x^r$; $\GTz$ is its subgroup of the pairs
with $f$ in the commutator subgroup. Harbater and Schneps identified $\GTz$ with a group of outer automorphisms of
the profinite fundamental group of the moduli space $\mathcal M_{0,4}$ of four distinct ordered points on the
projective line \cite[Main Theorem (a)]{HS}, and it is called the gentle version in \cite{DG}. The absolute Galois group $\GQ$ embeds in $\GT$, with $\lambda$ the cyclotomic character
\cite{D,I}. Whether $\GQ=\GT$ is not known.

Write $B_3=\langle u,v\mid uvu=vuv\rangle$. Every $F\in\GT$ acts on the profinite braid groups $\Bh_n$; on
$\Bh_3$ the action is $u\mapsto u^\lambda$, $v\mapsto f(u^2,v^2)^{-1}v^\lambda f(u^2,v^2)$. Comparing the Galois
actions on $\Gh_{0,5}$ and $\Gh_{1,2}$, Nakamura found \cite[Theorem~4.16]{Na} (quoted as \cite[Theorem~2.1]{NS}) that Galois elements satisfy, in $\Bh_3$,
\[
 f(u,v^4)=v^{8\rho_2}\,f(u^2,v^2)\,u^{4\rho_2}\,(uv)^{-6\rho_2},\tag{IV}
\]
where $\rho_2=\rho_2(F)\in\Zh$ is defined for every $F\in\GT$ (Definition~\ref{def:rho}) and is, for a Galois
element, the Kummer cocycle of the roots of $2$ \cite[\S1 and Definition~5.1]{NS}. Nakamura and Schneps defined
$\mathrm{I}\Gamma\subset\GT$ by (IV) and a second relation $(\mathrm{III}')$ in $\Gh_{0,[5]}$, proved that
$\GQ\subset\mathrm{I}\Gamma$ and that $\mathrm{I}\Gamma$ acts on $\Gh(\Sigma)$ for every surface $\Sigma$,
compatibly with inclusions of subsurfaces \cite[Theorems 1.2--1.4]{NS} (the relation $(\mathrm{III}')$ and the group,
with \cite[Theorems 1.1 and 1.2]{NS}, were first announced with Lochak in \cite{LNS97}, as \cite[\S1]{NS} records); they ``leave it open to settle
(in-)equalities between consecutive terms of $\GQ\subset\mathrm{I}\Gamma\subset\GT$'' \cite[\S1]{NS}. Hatcher,
Lochak and Schneps \cite{HLS} had defined the group $\Lambda$ of the $f$ with $(1,f)\in\GT$ that satisfy one
relation (R) in the mapping class group of a torus with two boundary circles, and had shown that $\Lambda$ acts on
the tower of all pure profinite mapping class groups by explicit formulas attached to pants decompositions.
Relation (R) is the algebraic form of their hexagonal cycle (6AS) of four associativity moves and two simple moves
among the pants decompositions of that surface: it is what their action needs in order to respect this cycle
\cite[\S2 and the proof of Lemma~6]{HLS}. In
February 2026 Lochak, Nakamura and Schneps \cite{LNS} proved that all of $\GT$ acts on $\Gh_{g,0}$ and $\Gh_{g,1}$
for every $g\ge1$, and wrote of the added condition that ``it is unclear, however, whether the additional condition
actually defines a proper subgroup of $\GT$'' \cite[\S1]{LNS}.

\begin{theorem}\label{thm:IV}
Relation $(\mathrm{IV})$ holds in $\Bh_3$ for every $F=(\lambda,f)\in\GT$, with $\rho_2=\rho_2(F)$.
\end{theorem}

So the subgroup $\mathrm{I}\Gamma$ of Nakamura and Schneps is defined inside $\GT$ by $(\mathrm{III}')$ alone;
Theorem~\ref{thm:IIIp} shows that $(\mathrm{III}')$ holds on $\GT$ as well. For
elements with $\lambda=1$ and $\rho_2=0$ relation (IV) reads $f(u,v^4)=f(u^2,v^2)$, and Schneps showed that this
form implies (R) \cite[p.~670]{S}. Call $F\in\GT$ \emph{normalized} if $\lambda_F=1$ and $\rho_2(F)=0$; the
normalized elements form a closed subgroup $\Lambda_0$ of $\GT$.

\begin{theorem}\label{thm:Lambda}
Every $F\in\GT$ is a product $F=F_*\sigma$ with $\sigma\in\GQ$ and $F_*=(1,f_*)$ normalized, and $f_*\in\Lambda$
for every normalized element. Thus $\GT=\Lambda_0\cdot\GQ$ with $\Lambda_0\subset\Lambda$.
\end{theorem}

Before this, the elements of $\Lambda$ known explicitly were Galois: $\Lambda$ contains the absolute Galois group
of the field generated by all roots of unity and all roots of $2$ \cite[p.~3]{HLS}. Theorem~\ref{thm:Lambda} says
that, up to Galois elements, every element of $\GT$ acts on the whole pure tower by the formulas of \cite{HLS}. In
their terms, where (3A), (3S) and (5A) are the cycles of three associativity moves in a subsurface that is a sphere
with four holes, of three simple moves in a torus with one hole, and of five associativity moves in a sphere with five
holes \cite[\S2, p.~9]{HLS}: every element of $\GT$ with $\lambda=1$ respects these cycles of pants decompositions,
by (II) and (III), and up to Galois elements it also respects the hexagonal cycle (6AS) \cite[proof of Lemma~6]{HLS}.

\subsection*{The application}
The modular group $B=B_3/\langle(uv)^3\rangle\cong C_2*C_3$ is the orbifold fundamental group of the moduli of
elliptic curves up to $\pm1$, based at the cusp. Put $s=uvu$, $r=uv$; they generate the stabilizers of the two
elliptic points, the curves $y^2=x^3-x$ and $y^2=x^3+1$ with complex multiplication by $\Z[i]$ and $\Z[\omega]$.
An element $F=(1,f)$ of $\GTz$ acts on $\Bh$ and sends $s$ and $r$ to conjugates
$\beta s\beta^{-1}$ and $ArA^{-1}$ by unique elements $\beta,A$ of the pure subgroup
$\Fh=\overline{\langle u^2,v^2\rangle}$. On a subgroup $H_0$ of index at most three in the elements with
$\lambda=1$, the images of these two \emph{frames} in $\PSL_2(\Z/12)$ define two characters $a_2,a_3:H_0\to\F_2$ and
$\delta=a_2+a_3$ (Section~\ref{sec:delta}). Normalized elements lie in $H_0$.

\begin{theorem}\label{thm:delta}
$\delta(F)=0$ for every normalized $F\in\GT$.
\end{theorem}

\begin{corollary}\label{cor:Delta}
Let $\Delta:\GT\to\F_2$ be a homomorphism that is trivial on $\GQ$ and equal to $\delta$ on $\Lambda_0$. Then
$\Delta=0$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:Lambda}, $\Delta(F)=\Delta(F_*)+\Delta(\sigma)=\delta(F_*)=0$.
\end{proof}

\subsection*{Relation $(\mathrm{III}')$ and the questions of Lochak}
Three further statements are stated in full and proved in Section~\ref{sec:IIIp}.

\emph{Relation $(\mathrm{III}')$} (Theorem~\ref{thm:IIIp}). For every $F=(\lambda,f)\in\GT$,
\[
 f(\tau_1\tau_3,\tau_2^2)=g(x_{45},x_{51})\,f(x_{12},x_{23})\,f(x_{34},x_{45})\qquad\text{in }\Gh_{0,[5]},
\]
where the $\tau_i$ are the standard generators, the $x_{ij}$ are the standard twists and $g\in\Fh_2$ is the element
with $f(x,y)=g(y,x)^{-1}g(x,y)$, introduced by Lochak and Schneps \cite[Theorem~2]{LS97}. Nakamura and Schneps prove
this for Galois elements \cite[Theorem 1.1]{NS}. The
proof for all of $\GT$ takes one page: the pentagon says that the right side commutes with an involution of
$\Gh_{0,[5]}$; by the theorem of Boggi and Zalesskii it then lies in the completion of the discrete centralizer; and
an element of that group is determined by its image when the fifth point is forgotten.

\emph{The group of Nakamura and Schneps} (Corollary~\ref{cor:IG}). $\mathrm{I}\Gamma=\GT$. So the representations
of $\mathrm{I}\Gamma$ in $\Aut\Gh(\Sigma)$, which Nakamura and Schneps construct for every surface $\Sigma$ with a
quilt decomposition and prove compatible with the inclusions of subsurfaces \cite[Theorems 1.3 and 1.4]{NS}, are
representations of $\GT$.

\emph{The questions of Lochak} (Corollary~\ref{cor:Lochak}). Lochak calls two elements $F_0,F_1$ of $\GT$ a
compatible pair if the outer actions they define on a piece of type $(0,5)$ and on a piece of type $(1,2)$ of a
surface of type $(1,3)$ agree where the two pieces meet; this is one equation in $\Bh_3$
\cite[Definition 5.4]{Lo}. The compatible pairs form a subgroup of $\GT$ \cite[Proposition--Definition 5.6]{Lo},
and those with $F_0=F_1$ are the elements that satisfy (IV) \cite[pp.~58 and 60]{Lo}. He proves that the group of
compatible pairs is the group of inertia-preserving outer automorphisms of the procongruence mapping class group of
every surface of generic type \cite[Theorem 5.10]{Lo}, and asks whether every compatible pair has $F_0=F_1$, whether
the group of compatible pairs is $\GT$, and whether (IV) holds on all of $\GT$ \cite[p.~62]{Lo}. By
Theorem~\ref{thm:IV} the answer to the three questions is yes, and with his theorem
$\Out^*(\check\Gamma(S))\cong\GT$ for every surface $S$ of type $(g,n)$ with $g\ge1$, $3g-3+n>2$ and
$(g,n)\ne(2,0)$.

\subsection*{What it means, and what is not proved here}
In arithmetic terms the two bits compare two descriptions of one field. For a Galois element with $\lambda=1$ both
record the sign by which it moves $(3/4)^{1/4}$: this number generates the $4$-division field of the curve with
$j=0$ and the field of the $x$-coordinates of the $3$-division points of the curve with $j=1728$, over the
cyclotomic field. This description, the existence of a continuous character $\Delta$ of all of $\GTz$ that
restricts to $\delta$ and vanishes on $\GQ$, and the existence of an element of $\GTz$ on which it is $1$, are
results of the longer text behind this note (see ``Authorship and license''). \emph{They are cited from that text and
have not been refereed; they are not proved here and are not used in the proofs of Theorems
\ref{thm:IV}--\ref{thm:delta}.} Of the facts behind them, only the equality of the second of the two fields with
$\Q(i,(3/4)^{1/4})$ has been verified independently. Granting them, Corollary~\ref{cor:Delta}
says: the two frames at the elliptic points can disagree on the hexagon group, and the pentagon relation forces
them to agree. The inclusion $\GT\subset\GTz$ is clear from the definitions \cite[p.~2]{DG}, and it is strict. Drinfeld
observed the difference at the level of graded Lie algebras over a field $k$ of characteristic zero. His Lie algebra
$\mathfrak{grt}_1(k)$ consists of the Lie formal series $\psi(A,B)$ in two variables that satisfy $\psi(B,A)=-\psi(A,B)$,
the two relations $\psi(C,A)+\psi(B,C)+\psi(A,B)=0$ and $[B,\psi(A,B)]+[C,\psi(A,C)]=0$ for $A+B+C=0$, and a pentagon
relation \cite[(5.17)--(5.20), p.~171]{D}. The Lie algebra $\mathrm{Ih}(k)$, named after Ihara, is defined by the same
relations without the pentagon \cite[\S6, p.~176]{D}, and contains $\mathfrak{grt}_1(k)$. Both are graded by degree, a superscript~$n$ marking the component of degree~$n$ \cite[\S6, p.~176]{D}, and in degree~$7$ Drinfeld states that $\dim\mathfrak{grt}_1^7(k)=1$, while $\dim\mathrm{Ih}^7(k)=2$ by the values
listed on the same page \cite[\S6, Remark~2 after the Questions, p.~179]{D}. For the profinite
groups the inclusion is proper by \cite[Theorem~A]{Quad}, which constructs countably many independent continuous
quadratic characters of $\GTz$ that vanish on $\GT$. The nonvanishing just quoted would give a further proof; it
has not been refereed. Granting it, what the character adds is an explicit level-twelve invariant that separates
the two groups, with this meaning.

\subsection*{Credit}
Relation (IV) is Nakamura's \cite[Theorem~4.16]{Na}, and the group it defines with $(\mathrm{III}')$ is Nakamura and
Schneps's, announced with Lochak in \cite{LNS97}; that Galois elements satisfy it is their theorem \cite[\S1]{NS}. The group $\Lambda$, the relation (R) and the action through
the complex of pants decompositions are due to Hatcher, Lochak and Schneps \cite{HLS}, whose theorem that this
complex is simply connected, with the cycles (3A), (3S), (5A), (6AS) and the commutation squares of moves in
disjoint subsurfaces as faces
\cite[\S2, Theorem~2]{HLS}, underlies the later work on these relations, \cite{NS} among it
\cite[\S8, Theorem~8.2 and the paragraph before it]{NS}. The implication from the
normalized relation (IV) to (R) is Schneps's \cite[p.~670]{S}. Collas showed that for an element of $\GT$ the two
relations $(\mathrm{III}')$ and (IV) together are equivalent to one relation in $\Gh_{0,[5]}$ coming from elements of
finite order, so that this relation cuts $\mathrm{I}\Gamma$ out of $\GT$ \cite[Propositions 1.2.4 and 1.2.5]{CoT},
\cite{Co12}; he proved that $\mathrm{I}\Gamma$ acts on the full mapping class groups $\Gh_{g,[n]}$ and, in genus zero
and one, on their elements of prime order by conjugation and raising to the power $\lambda$
\cite[Theorems 1.2.6, 3.1.6 and 4.3.3]{CoT}, \cite{Co,Co12}. By Corollary~\ref{cor:IG} these statements hold for
every element of $\GT$. What is added here is the passage from Galois
elements to all of $\GT$ in Theorem~\ref{thm:IV}, its consequence Theorem~\ref{thm:Lambda}, and
Theorem~\ref{thm:delta}. The proofs rest on three theorems of others: the theorem of Boggi and Zalesskii that a
finite $p$-subgroup of the profinite completion of a mapping class group of genus at most two is conjugate into the
discrete group, with the expected normalizer \cite{BZ}; the action of $\Lambda$ \cite{HLS}; and the theorem of
Hoshi, Minamide and Mochizuki that $\Out(\Gh_{0,m})=\GT\times\mathfrak S_m$ for $m\ge5$
\cite[Corollary C]{HMM}. Relation $(\mathrm{III}')$, the group $\mathrm{I}\Gamma$ and its representations are due
to Nakamura and Schneps \cite{NS}; compatible pairs, the groups they form and the theorem identifying them with
automorphism groups are due to Lochak \cite{Lo}, who asked the questions answered in Corollary~\ref{cor:Lochak}.
What is added for these is Theorem~\ref{thm:IIIp} and the deduction of the two corollaries. Drinfeld's
semigroup for (I) and (II), whose group of invertible elements contains $\GTz$ as the subgroup of the pairs with $f$
in the commutator subgroup, is in \cite[\S4, p.~167]{D}, and the comparison of Lie algebras quoted above is his
\cite[\S6]{D}.

\subsection*{Context}
The idea of reading relations of $\GT$ off special loci of moduli spaces, where curves have automorphisms, goes back
to Nakamura and Tsunogai \cite{NT} and to Lochak, Nakamura and Schneps \cite{LNS04}, who derive in this way
relations for Galois elements on $\mathcal M_{0,4}$ and $\mathcal M_{0,5}$ and note that it is not known whether they
hold on all of $\GT$ \cite[\S1]{LNS04}; in \cite{S}, (IV) and $(\mathrm{III}')$ are derived from one special
morphism for the elements that respect it, and the action on torsion of the mapping class groups of genus zero and
one was studied by Collas \cite{Co,Co12,CoT}. Our proof
of Theorem~\ref{thm:IV} is of this kind, with the theorem of \cite{BZ} supplying, for every element of $\GT$, the
conjugation that the earlier works assume. The results of \cite{LNS} concern the groups with at most one marked
point and all of $\GT$, without the compatibility with subsurfaces; they neither use nor imply (IV), and
Theorem~\ref{thm:Lambda} does not give their theorem. Basualdo Bonatto and Robertson \cite{BBR} build a modular
operad of mapping class groupoids on which the subgroup of Nakamura and Schneps acts after completion; by
Corollary~\ref{cor:IG} that subgroup is $\GT$. Lochak \cite{Lo} determines the automorphisms of procongruence
curve complexes and asks whether (IV) holds on $\GT$. Furusho's
survey of 2002 records that it was not known whether $(\mathrm{III}')$, (IV) and other relations satisfied by Galois
elements follow from (I), (II) and (III) \cite[p.~191]{Fu}. Boggi's preprint \cite{Bo} states that $\GT$ embeds in outer automorphism groups
of profinite completions of pure mapping class groups; we come back to it in Remark~\ref{rem:context2}. We know of no
earlier statement of Theorems \ref{thm:IV}--\ref{thm:delta}; a search of arXiv and of Hexagon on 23 November 2026
found none. For Theorem~\ref{thm:IIIp} a search of 24 November found none either, with one sentence of \cite{Lo} to
be mentioned (Remark~\ref{rem:context2}).

\subsection*{Scope}
We do not decide whether $\GQ=\GT$. We do not compare the actions now available for every element of $\GT$ on
mapping class groups of positive genus: that of \cite{NS}, that of \cite{LNS} on the groups with at most one marked
point, that of \cite{Lo} on procongruence completions, and the one obtained from \cite{HLS} by
Theorem~\ref{thm:Lambda}. Theorem 5.10 of \cite{Lo} and Theorems 1.3 and 1.4 of \cite{NS} are used as published; we
have not checked their proofs.

\section{Proof overview}

\emph{The difficulty.} Relation (IV) compares $f$ on a half twist and a full twist, $f(u,v^4)$ against
$f(u^2,v^2)$. For Galois elements it expresses that two maps between moduli spaces are defined over $\Q$. An
element of $\GT$ is only an automorphism of profinite groups, and such maps are not part of the structure it is
known to respect.

\emph{The idea.} Use a locus where curves have automorphisms. In the moduli of ten points on the sphere, the
configurations invariant under the Klein four-group $\{\pm t^{\pm1}\}$ form a thrice-punctured sphere. This locus
maps to the moduli of four points in two unordered pairs in two ways, by remembering two different quartets, and the
two maps differ by an automorphism $S$ of the target that exchanges a half-twist cusp with a full-twist cusp. An
element $F$ of $\GT$ acts on $\Gh_{0,[10]}$. By the theorem of Boggi and Zalesskii the image of the four-group is
conjugate to a discrete four-group, hence, after a correction that both forgetting maps kill, equal to it; $F$ then
acts on its centralizer, compatibly with both maps. So the standard action on the four-point group commutes with
$S$ up to an inner automorphism (Proposition~\ref{prop:swap}). Centralizers in a free product turn this into one
equation, and abelianization on a subgroup of index two gives (IV) with a coefficient $c$; a second character
computation shows $c=\rho_2$ (Section~\ref{sec:IV}).

\emph{From (IV) to the tower.} Multiplying by a Galois element makes $\lambda=1$ and $\rho_2=0$; Schneps's
computation gives (R), so the action of \cite{HLS} is available (Section~\ref{sec:Lambda}). We extend it to mapping
classes that permute marked points and check that it commutes with forgetting a point (Section~\ref{sec:genusone}).

\emph{The character.} For Theorem~\ref{thm:delta} the same method is used in genus one, twice. The translations by
points of order three form a group $C_3^2$ in the mapping class group of a torus with nine marked points; its
normalizer contains a copy of $\SL_2(\Z)$, on which a normalized $F$ acts as on $\Gh_{1,1}$. Dividing by the
elliptic involution and forgetting three branch points leads to a sphere with five marked points, and the double
cover branched at the images of the points of order three is again a torus with two marked points. A classical
identity makes this torus the curve $y^2=x^3+1$, whatever the curve one starts from: the modular orbifold is
identified with the quotient of the punctured hexagonal curve by its automorphism group $\mu_6$. So $F$ acts
compatibly on the modular group and on a subgroup $G_3$ of $\Gh_{1,2}$ isomorphic to it
(Proposition~\ref{prop:H}). Under this isomorphism the frame of $F$ at the point of order three becomes a
six-fold symmetry of a lattice, the frame at the point of order two a translation, and the two bits are read off
the same matrix modulo $4$ and modulo $3$ (Section~\ref{sec:proof}). The hypothesis $\rho_2=0$ is used to have the
action of \cite{HLS}; the pentagon is used through \cite{HLS} and \cite{HMM}.

\emph{Relation $(\mathrm{III}')$ and the questions of Lochak.} Relation $(\mathrm{III}')$ compares the
value of $f$ on a group of mapping classes that commute with an involution $\varepsilon$ of the sphere with five
marked points, the left side, with a product of values of $f$ on twists, the right side. Applying $\varepsilon$ to
the right side and using the pentagon gives the same element back; this is how Nakamura and Schneps deduce the
pentagon from $(\mathrm{III}')$, read backwards. So the right side commutes with $\varepsilon$, and by the theorem of
Boggi and Zalesskii it lies in the completion of the discrete centralizer, as the left side does. On the pure part
of that centralizer, forgetting the fifth point, which $\varepsilon$ fixes, is injective, and it sends both sides to
$f(u^2,v^2)$ (Section~\ref{sec:IIIp}). The action of $F$ on $\Gh_{0,[5]}$ is not used. Lochak's questions are then
a matter of rewriting (IV): his compatibility condition for the pair $(F,F)$ is relation (IV), because
$(uv^2)^2=(uv)^3$ is central in $B_3$.

\section{Conventions}\label{sec:conv}

\subsection*{Groups}
Completions are profinite completions; $\overline{X}$ is the closure of $X$. We multiply in $\GTz$ so that
$F\mapsto\Phi_F$ is a homomorphism, where $\Phi_F(x)=x^\lambda$, $\Phi_F(y)=f^{-1}y^\lambda f$. For
$\sigma\in\GQ$, $\lambda$ is the cyclotomic character. $\Gamma_{g,[n]}$ is the mapping class group of an oriented
surface of genus $g$ with $n$ marked points, which may be permuted; $\Gamma_{g,n}$ is its pure subgroup. A subscript
such as $[9]+[3]$ means that two sets of marked points are preserved separately.

\subsection*{Braids}
$B_n$ has generators $\sigma_1,\dots,\sigma_{n-1}$; in $B_3$ we write $u,v$, and in $B_4$ we write $a,b,c$. Put
$y_i=\sigma_{i-1}\cdots\sigma_1^2\cdots\sigma_{i-1}$. We use the following known facts.
\begin{itemize}
\item[(B1)] For $F\in\GTz$ the formulas $u\mapsto u^\lambda$, $v\mapsto f(u^2,v^2)^{-1}v^\lambda f(u^2,v^2)$ define an
automorphism $\Phi_F$ of $\Bh_3$, with $\Phi_F((uv)^3)=(uv)^{3\lambda}$ \cite{LS,HS}.
\item[(B2)] For $F\in\GT$ and $n\ge3$ the formulas $\sigma_1\mapsto\sigma_1^\lambda$,
$\sigma_i\mapsto f(y_i,\sigma_i^2)^{-1}\sigma_i^\lambda f(y_i,\sigma_i^2)$ define an automorphism $A_F$ of $\Bh_n$
\cite{D,LS}, \cite[Theorem 2.1]{LNS}. It induces the identity on permutations and descends to the quotient
$\Gh_{0,[n]}$ and to the quotient by the centre, which is the stabilizer of one point in $\Gh_{0,[n+1]}$.
\item[(B3)] \emph{Forgetting.} Let $M_S\subset\Gamma_{0,[n]}$ be the stabilizer of a set $S$ of marked points and
$p_S:M_S\to\Gamma_{0,[S]}$ the map forgetting the others. For $F\in\GT$ there is a pure $g\in\Gh_{0,S}$ with
$p_S\circ A_F=\Ad(g)\circ A_F\circ p_S$ on $\widehat M_S$.
\end{itemize}
For (B3), see \cite[\S3.1]{HS}; the proof is short. If $S$ is the set of the first $k$ strands, $p_S$ is induced by
deleting the last $n-k$ strands of braids that preserve the first $k$; this group is generated by the $\sigma_i$
with $i\ne k$ and by $\sigma_k^2$. For $i<k$ the formula for $A_F(\sigma_i)$ is the same word in $\Bh_k$; for $i>k$,
and for $\sigma_k^2$, the generator dies and its image under $A_F$, a conjugate of a power of it by a pure braid,
dies too. So $p_S$ commutes with $A_F$. In general conjugate $S$ to the first $k$ strands by a braid $b$, and note
that $A_F(b)b^{-1}$ is pure.

\begin{itemize}
\item[(F)] \emph{Completion of a free normal subgroup.} Let $\Pi$ be a normal subgroup of a group $A$ that is free
of finite rank $r\ge2$. Then the profinite topology of $A$ induces the full profinite topology on $\Pi$, and
$1\to\widehat\Pi\to\widehat A\to\widehat{A/\Pi}\to1$ is exact; see also \cite{A}.
\end{itemize}
For (F), let $N$ be a characteristic subgroup of finite index of $\Pi$, $D=\Pi/N$, $\ell$ a prime larger than
$|D|(r-1)$, and $N_1=[N,N]N^\ell$. On the cover with group $D$ of a rose with $r$ petals, a nontrivial element of
$D$ has trace $0$ on the cellular chains, hence trace $1$ on $N/N_1=H_1(N,\F_\ell)$, whose dimension
$1+|D|(r-1)$ is not $1$ modulo $\ell$. So $D$ acts faithfully on $N/N_1$, the centre of $\Pi/N_1$ has trivial image
in $D$, and the kernel of the finite quotient $A\to\Aut(\Pi/N_1)$ meets $\Pi$ inside $N$.

\subsection*{The modular group, frames and $\rho_2$}
Let $B=B_3/\langle(uv)^3\rangle$, $s=uvu$, $r=uv$, $\tau=sr$. Then $s^2=r^3=1$, $B=\langle s\rangle*\langle
r\rangle$ and $\tau=u^{-1}$. The elements $x=u^2$, $y=v^2$ freely generate the kernel $F$ of $B\to\mathfrak S_3$,
and $sxs^{-1}=y$. We identify $\Fh$ with $\Fh_2$; by (B1) every $F\in\GTz$ acts on
$\Bh=\widehat{C_2}\amalg\widehat{C_3}$, by the identity on $\mathfrak S_3$ and by $\Phi_F$ on $\Fh$. Let
$\vartheta=\Ad(s)|_{\Fh}$, which exchanges $x$ and $y$.

We use the theorem of Herfort and Ribes \cite{HR}: in a free profinite product $G_1\amalg G_2$, every finite
subgroup is conjugate into a factor, and the centralizer of a nontrivial element of a factor lies in that factor.
In particular $C_{\Bh}(s)=\langle s\rangle$, $C_{\Bh}(r)=\langle r\rangle$, and
$C_{\Fh}(y)=\overline{\langle y\rangle}$.

\begin{lemma}\label{lem:frames}
Let $F\in\GTz$. There is a unique $\beta_F\in\Fh$ with $\Phi_F(s)=\beta_Fs\beta_F^{-1}$. If $\lambda_F=1$ there is
a unique $A_F\in\Fh$ with $\Phi_F(r)=A_FrA_F^{-1}$. Moreover $\beta_{FG}=\Phi_F(\beta_G)\beta_F$, and
$A_{FG}=\Phi_F(A_G)A_F$ when $\lambda_F=\lambda_G=1$.
\end{lemma}

\begin{proof}
$\Phi_F(s)$ has order two, so it is $gsg^{-1}$ for some $g\in\Bh$. Since $\Phi_F$ is the identity on $\mathfrak
S_3$, the image of $g$ commutes with that of $s$, so $g$ or $gs$ lies in $\Fh$. Uniqueness holds because
$C_{\Bh}(s)\cap\Fh=1$. If $\lambda=1$, $\Phi_F$ is the identity on $B^{\ab}=\Z/6$, where $r\ne r^{-1}$; so the
element $\Phi_F(r)$ of order three is conjugate to $r$, and the same argument applies. The product formulas follow
from uniqueness.
\end{proof}

\begin{definition}\label{def:rho}
For $F\in\GTz$, $\rho_2(F)\in\Zh$ is defined by $[\beta_F^{-1}]=(\rho_2(F),\rho_2(F))$ in
$\Fh^{\ab}=\Zh x\oplus\Zh y$.
\end{definition}

\begin{lemma}\label{lem:rho}
\textup{(a)} $f=\vartheta(\beta_F)\beta_F^{-1}$; so $g_F=\beta_F^{-1}$ satisfies $f(x,y)=g_F(y,x)^{-1}g_F(x,y)$, the
class of $\beta_F^{-1}$ is of the form $(\rho,\rho)$, and $\rho_2$ is the coefficient of \cite[Definition 5.1]{NS}.
\textup{(b)} $\rho_2(FG)=\rho_2(F)+\lambda_F\rho_2(G)$.
\textup{(c)} If $\lambda_F=1$ then $\rho_2(F)\in2\Zh$.
\textup{(d)} For $\sigma\in\GQ$, $\rho_2(\sigma)$ is the Kummer cocycle $\kappa_2$ of the positive roots of $2$:
$\sigma(2^{1/n})=\zeta_n^{\kappa_2(\sigma)}2^{1/n}$.
\end{lemma}

\begin{proof}
(a) From $y=sxs^{-1}$ we get
$\Phi_F(y)=\beta s\beta^{-1}x^\lambda\beta s^{-1}\beta^{-1}
=\beta\vartheta(\beta)^{-1}y^\lambda\vartheta(\beta)\beta^{-1}$. Comparing with $f^{-1}y^\lambda f$, the element
$f\beta\vartheta(\beta)^{-1}$ centralizes $y^\lambda$, so it is $y^e$ for some $e\in\Zh$. Abelianizing, with
$[\beta]=(b_1,b_2)$ and $[f]=0$, gives $(b_1-b_2,b_2-b_1)=(0,e)$; so $b_1=b_2$ and $e=0$.
(b) $\Phi_F$ acts on $\Fh^{\ab}$ by $\lambda_F$; apply Lemma~\ref{lem:frames}.
(c) In the quotient of $\Fh$ of nilpotency class two, relation (II) with $\lambda=1$ gives $[x,y]^{3e}=1$ for
$f=[x,y]^e$, so $f=1$ there. Writing $g_F=x^\rho y^\rho[x,y]^d$ one finds
$g_F(y,x)^{-1}g_F(x,y)=[x,y]^{\rho^2+2d}$, so $\rho^2\in2\Zh$.
(d) This is \cite[\S5, after Definition 5.1]{NS}.
\end{proof}

For $F\in\GT$, the element $g_F$ and the frame at the point of order three play the role of the elements $g$ and
$h$ that Lochak and Schneps attach to every element of $\GT$ at the points of $\mathcal M_{0,4}$ with automorphisms of
order two and three \cite[Theorem~2]{LS97} (recalled in \cite[Theorem~1]{LNS04}); for $g$ this is part~(a). Here
they are obtained on $\GTz$, the second for $\lambda_F=1$. For Galois elements, Nakamura and Tsunogai expressed $g$ and $h$ through $f$
\cite{NT} (see \cite[Theorem~2]{LNS04}).

\section{Relation (IV)}\label{sec:IV}

\subsection*{The coloured four-point group}
Let $R_0=\langle d,z\mid(zd)^2=1\rangle$ and $R=\widehat{R_0}$. With $a=zd$ we have
$R_0=\langle a\rangle*\langle d\rangle\cong C_2*\Z$. The map $\iota_0:d\mapsto u$, $z\mapsto v^2$ identifies $R_0$
with the subgroup of index three of $B$ that is the image of $J=\langle u,v^2\rangle\subset B_3$; one has
$(uv^2)^2=(uv)^3$, and $J$ has the presentation $\langle u,z\mid(uz)^2=(zu)^2\rangle$. Geometrically $R_0$ is the
orbifold fundamental group of the moduli $\mathcal R$ of four points on the sphere in two unordered pairs: for
the quartet $\{0,\infty\},\{t,1/t\}$ the coordinate is $w=t^2+t^{-2}$, and $\mathcal R$ is the $w$-line with a cusp
at $w=\infty$, where points of different pairs meet, a cusp at $w=2$, where the two points of a pair meet, and a
point of order two at $w=-2$. The loops $z$ and $d$ go around $\infty$ and $2$. In terms of mapping classes, $R_0$
is the group of classes of the four-pointed sphere preserving each pair, modulo the class that flips both pairs;
it is the image of that group in $\Gamma_{0,[4]}/V=B$, where $V$ is the normal four-group.

By (B1), $F\in\GTz$ acts on $R$ through $\iota_0$:
\[
 \Phi_R(d)=d^\lambda,\qquad \Phi_R(z)=h\,z^\lambda h^{-1},\qquad h=f(z,d^2).
\]
For $F\in\GT$ this is the action induced by $A_F$ on $\Gh_{0,[4]}$, because the projection of the sphere braid
group on four strands to $B$ sends $(\sigma_1,\sigma_2,\sigma_3)$ to $(u,v,u)$ and $f(vu^2v,u^2)=1$ in $\Bh$. Let
$S$ be the automorphism of $R_0$ exchanging $d$ and $z$.

\begin{proposition}\label{prop:swap}
For every $F\in\GT$ there is $g_0\in R$ with $S\Phi_RS=\Ad(g_0)\Phi_R$.
\end{proposition}

The proof occupies the next three subsections.

\subsection*{Finite $p$-subgroups}
\begin{lemma}\label{lem:BZ}
Let $\Gamma$ be a subgroup of finite index of a mapping class group $\Gamma_{g,[n]}$ with $g\le2$ and $2g-2+n>0$,
let $P$ be a normal subgroup of finite index of $\Gamma$, and let $H\subset\Gamma$ be a finite $p$-group with
$H\cap P=1$.
\begin{itemize}
\item[(a)] Let $\alpha$ be a continuous automorphism of $\widehat\Gamma$ that preserves $\widehat P$ and induces the
identity on $\Gamma/P$. Then there are $e\in\widehat P$ and a homomorphism $h\mapsto h'$ from $H$ to $\Gamma$ with
$h'\in Ph$ and $\alpha(h)=eh'e^{-1}$ for all $h\in H$.
\item[(b)] $N_{\widehat\Gamma}(H)=\overline{N_\Gamma(H)}$ and $C_{\widehat\Gamma}(H)=\overline{C_\Gamma(H)}$.
\end{itemize}
The same holds for a group $\Gamma=K\rtimes H$ when $K$ has a subgroup of finite index that is an iterated
extension of finitely generated free groups.
\end{lemma}

\begin{proof}
Mapping class groups of genus at most two, and hence their subgroups of finite index, are good and of finite
virtual cohomological type, so the theorem of Boggi and Zalesskii applies to them: every finite $p$-subgroup of the
completion is conjugate to a subgroup of the discrete group, and normalizers of finite $p$-subgroups of the
discrete group are the closures of the discrete normalizers \cite[Theorem A and the theorem on hyperelliptic
mapping class groups of the last section]{BZ}. The groups $K\rtimes H$ of the last sentence satisfy the same
hypotheses. (a) Apply this to the group $PH=P\rtimes H$, whose completion is $\widehat P\rtimes H$ and contains
$\alpha(H)$: there are $g=e h_0$, with $e\in\widehat P$ and $h_0\in H$, and a finite $H''\subset PH$ with
$\alpha(H)=gH''g^{-1}$. Put $h'=e^{-1}\alpha(h)e\in h_0H''h_0^{-1}\subset\Gamma$; modulo $\widehat P$ it is $h$.
(b) The first equality is the cited statement. The centralizer is the kernel of
$N_{\widehat\Gamma}(H)\to\Aut(H)$, hence open in the closure of $N_\Gamma(H)$; an open subgroup of the closure of a
subgroup $N$ is the closure of its intersection with $N$, which here is $C_\Gamma(H)$.
\end{proof}

\subsection*{The Klein configuration}
Let $H=\{1,a,b,ab\}$ act on $\mathbf P^1$ by $a(t)=-t$, $b(t)=1/t$, and let
$Z=\mathbf P^1\setminus\{0,\infty,\pm1,\pm i\}$. For $t\in Z$ let $x(t)$ be the configuration of ten labelled
points
\[
 A_\pm=(0,\infty),\quad B_\pm=(1,-1),\quad C_\pm=(i,-i),\quad D_h=h(t)\ (h\in H).
\]
It is invariant under $H$, which permutes the labels. Fix $t_0=1+\sqrt2$ and use $x(t_0)$ as reference surface.
Then $H$ is a subgroup of $M=\Gamma_{0,[10]}$. Let $G\subset M$ be the group of classes whose permutation of the
labels commutes with those of $H$, $P=\Gamma_{0,10}$, and $N=C_G(H)$.

\emph{The discrete centralizer.} A class in $N$ is represented by a homeomorphism commuting with $H$, because the
fixed locus of $H$ in Teichm\"uller space is connected \cite{K}. It descends to the quotient sphere
$\mathbf P^1/H$, with coordinate $w=t^2+t^{-2}$, and fixes there the images $\infty,2,-2$ of the pairs $A,B,C$,
whose stabilizers in $H$ are different, and the image of $D$. Hence $N/H$ is the pure mapping class group of a
sphere with four marked points, that is,
\[
 N/H\;\cong\;\pi_1\bigl(\mathbf P^1_w\setminus\{\infty,2,-2\},\,w_0\bigr),\qquad w_0=6,
\]
a loop being the motion of the point $D$.

\emph{The correction.} Let $F\in\GT$ and $\alpha=A_F$ on $\widehat M$. By Lemma~\ref{lem:BZ}(a), applied to
$\Gamma=G$, there are $e\in\widehat P$ and $h\mapsto h'$ with $\alpha(h)=eh'e^{-1}$, where $h'$ and $h$ permute
the labels in the same way. The finite group $\{h'\}$ acts by M\"obius transformations on a sphere with ten marked
points \cite{K}. Put $A_+,A_-,B_+$ at $0,\infty,1$. Then $a'$, which fixes $A_\pm$ and has order two, is $t\mapsto-t$;
$b'$ exchanges $0,\infty$ and fixes $1$, so it is $t\mapsto1/t$; hence $B_-=-1$, the fixed points $C_\pm$ of $a'b'$
are $\pm i$ in one of two orders, and $D_h=h(t_1)$ for some $t_1\in Z$. The configuration is $x(t_1)$, or $x(t_1)$
with the labels $C_+,C_-$ exchanged. Since $Z$ is connected, a path from $t_0$ to $t_1$ gives $p\in P$ with
$h'=php^{-1}$ in the first case and $h'=p\theta h\theta^{-1}p^{-1}$ in the second, where $\theta\in G$ is a half
twist exchanging $C_+$ and $C_-$ in a disc containing no other marked point. So there is
$e_1\in\widehat P\cup\widehat P\theta$ such that
\[
 \alpha'=\Ad(e_1^{-1})\circ A_F\quad\text{fixes $H$ pointwise.}
\]
By Lemma~\ref{lem:BZ}(b), $\alpha'$ preserves $C_{\widehat G}(H)=\overline N$ and induces an automorphism
$\alpha_N$ of $\overline N/H$.

\subsection*{The two forgetting maps}
Let $M_b\subset M$ be the stabilizer of the sets $\{A_+,A_-\}$ and $\{D_1,D_b\}$. Then $N_b=N\cap M_b$ has index two
in $N$, $N=HN_b$ and $H\cap N_b=\langle b\rangle$. Forgetting the six other points maps $M_b$ to the group of
classes of a four-pointed sphere preserving two pairs, and $b$ to the class flipping both. So we get
$q_b:N/H\to R_0$. On the locus $Z$ the retained quartet is $\{0,\infty\},\{t,1/t\}$, with coordinate $w$. Hence
$q_b$ is induced by the inclusion of $\mathbf P^1_w\setminus\{\infty,2,-2\}$ in $\mathcal R$; it is surjective.
In the same way the stabilizer $M_a$ of $\{B_+,B_-\}$ and $\{D_1,D_a\}$ gives $q_a:N/H\to R_0$. Its quartet
$\{1,-1\},\{t,-t\}$ is carried by the map $\xi\mapsto(\xi-1)/(\xi+1)$ to $\{0,\infty\},\{r,1/r\}$ with
$r=(t-1)/(t+1)$, and
\[
 r^2+r^{-2}=\frac{2(w+6)}{w-2}=:T(w).
\]
$T$ is an involution of $\mathcal R$ that fixes $w=-2$ and $w_0=6$ and exchanges the two cusps. So
$q_a=T_*\circ q_b$, where $T_*$ maps the conjugacy class of $d$ to that of $z$ and conversely. We claim
that $T_*=\Ad(g_1)S$ with $g_1\in R_0$. By the generators of Fouxe-Rabinovitch for the automorphism group of a
free product \cite{FR}, $\Aut(R_0)$ is generated by the inner automorphisms, the partial conjugations, which here
are inner, and the automorphisms $\iota:d\mapsto d^{-1}$, $t:d\mapsto da$ and $t':d\mapsto ad$, each fixing $a$.
The order of $\Out(R_0)$ is not stated in \cite{FR}; we derive it. One has $t'=\Ad(a)t$, $t^2=1$ and
$\iota t\iota=\Ad(a)t$, so $\Out(R_0)$ consists of the classes of $1,\iota,t,t\iota$. They send the image $(1,0)$
of $d$ in $R_0^{\ab}=\Z\times\Z/2$ to $(1,0)$, $(-1,0)$, $(1,1)$, $(-1,1)$, so they are distinct. The image of
$z=ad^{-1}$ is $(-1,1)$. Hence a class that exchanges the conjugacy classes of $d$ and $z$ is that of $t\iota$;
both $T_*$ and $S$ are such classes.

\begin{proof}[Proof of Proposition~\ref{prop:swap}]
Both maps extend to $\overline N/H\to R$, surjectively. The element $e_1$ lies in the completion of $M_b\cap M_a$,
and its images under the two forgetting maps are pure, because $\theta$ is supported in a disc that contains only
forgotten points. By (B3) and the description of $\Phi_R$,
\[
 q_b\alpha_N=\Ad(g_b)\Phi_Rq_b,\qquad q_a\alpha_N=\Ad(g_a)\Phi_Rq_a
\]
for some $g_a,g_b\in R$. Substituting $q_a=\Ad(g_1)Sq_b$ in the second equation and using the first gives
$\Ad(g_1)S\Ad(g_b)\Phi_Rq_b=\Ad(g_a)\Phi_R\Ad(g_1)Sq_b$. As $q_b$ is surjective, $S\Phi_R$ and $\Phi_RS$ differ by
an inner automorphism.
\end{proof}

\subsection*{From the proposition to the relation}
Let $E\subset\Fh_2$ be the kernel of $x\mapsto1$, $y\mapsto0$ in $\Z/2$. It is free on $x^2$, $y$, $xyx^{-1}$, and
$f$, which has exponent sums zero, has class $(0,c,-c)$ in $E^{\ab}$ for a unique $c=c(f)\in\Zh$.

\begin{proposition}\label{prop:IVc}
For every $F\in\GT$: $f(u,v^4)=v^{8c}f(u^2,v^2)u^{4c}(uv)^{-6c}$ in $\Bh_3$, with $c=c(f)$.
\end{proposition}

\begin{proof}
Put $k=S(h)=f(d,z^2)$. Then $S\Phi_RS(z)=z^\lambda$ and $S\Phi_RS(d)=kd^\lambda k^{-1}$. Evaluate
$S\Phi_RS=\Ad(g_0)\Phi_R$ on $z$ and on $d$: $g_0h$ centralizes $z^\lambda$ and $k^{-1}g_0$ centralizes
$d^\lambda$. By \cite{HR}, applied to $R=\langle a\rangle\amalg\overline{\langle d\rangle}$ and to its image under
$S$, these centralizers are $\overline{\langle z\rangle}$ and $\overline{\langle d\rangle}$. So
$g_0=z^sh^{-1}=kd^t$ with $s,t\in\Zh$, that is,
\[
 z^s=k\,d^t\,h.
\]
The kernel $K_0$ of $R_0\to\Z/2$, $d\mapsto1$, $z\mapsto0$, is free on $z$ and $d^2$, since $dzd^{-1}=z^{-1}d^{-2}$.
The elements $h=f(z,d^2)$ and $k$ lie in $\widehat{K_0}$, so $t\in2\Zh$. In $K_0^{\ab}$, with basis $z,d^2$, the
class of $h$ is $0$. The substitution $x\mapsto d$, $y\mapsto z^2$ sends $x^2,y,xyx^{-1}$ to
$d^2,z^2,(z^{-1}d^{-2})^2$, of classes $(0,1),(2,0),(-2,-2)$; so the class of $k$ is $c(2,0)-c(-2,-2)=(4c,2c)$.
Abelianizing the displayed equation gives $(s,0)=(4c,2c+t/2)$: $s=4c$, $t=-4c$, and
$f(d,z^2)=z^{4c}f(d^2,z)d^{4c}$ in $R$. The preimage of $K_0$ in $J$ is $K_0\times\langle(uv)^3\rangle$, so the
kernel of $\widehat J\to R$ is $\overline{\langle(uv)^3\rangle}\cong\Zh$, and
$f(u,v^4)=v^{8c}f(u^2,v^2)u^{4c}(uv)^{3e}$ for some $e\in\Zh$. The character $u\mapsto1$, $v^2\mapsto0$ of $J$ takes
the value $2$ on $(uv)^3=(uv^2)^2$; applied to this equation it gives $0=4c+2e$.
\end{proof}

\begin{proposition}\label{prop:c}
$c(f)=\rho_2(F)$ for every $F\in\GT$.
\end{proposition}

\begin{proof}
Let $j=\Ad(u^{-1}s)\circ\iota_0:R\to\Bh$. Then $j(z)=x$, $j(d)=x^{-1}s$, $j(a)=s$, $j(d^2)=x^{-1}y^{-1}$, and the
image of $j$ contains $\Fh$. Let $\varphi=\Ad(h^{-1})\Phi_R$, so $\varphi(z)=z^\lambda$,
$\varphi(d)=h^{-1}d^\lambda h$. Since $\iota_0\Phi_R=\Phi_F\iota_0$, we have
$j\Phi_Rj^{-1}=\Ad(c_0\Phi_F(c_0)^{-1})\Phi_F$ with $c_0=u^{-1}s$, and
$c_0\Phi_F(c_0)^{-1}=u^{-1}s\beta s^{-1}\beta^{-1}u^{\lambda}=u^{-1}fu^\lambda$ by Lemma~\ref{lem:rho}(a). Also
$j(h)=f(x,x^{-1}y^{-1})=u^{-1}fu$, because $u^{-1}yu=x^{-1}y^{-1}$ in $B$. Hence
\[
 j\varphi j^{-1}=\Ad(u^{\lambda-1})\circ\Phi_F .
\]
Applying this to $j(a)=s$ gives $\varphi(a)=bab^{-1}$ with $b=z^{m}j^{-1}(\beta_F)$, $m=(\lambda-1)/2$.
From the proof of Proposition~\ref{prop:IVc}, $S\Phi_RS=\Ad(kd^{-4c})\Phi_R$; as $\Phi_R=\Ad(h)\varphi$ and
$S(h)=k$, this is $S\varphi S=\Ad(g)\varphi$ with $g=d^{-4c}h$. Evaluate both sides on $a$, using $S(a)=dad^{-1}$
and $S(\varphi(d))=k^{-1}z^\lambda k$: the left side is the conjugate of $a$ by
$k^{-1}z^\lambda k\cdot S(b)\cdot d$, the right side its conjugate by $gb$. The quotient of the two conjugators
centralizes $a$, so it lies in $\langle a\rangle$ \cite{HR}. Apply the character $L:R\to\Zh$ with $L(z)=1$,
$L(d)=-1$, which kills $a$ and satisfies $L\circ S=-L$. Since $L(j^{-1}x)=L(j^{-1}y)=1$, we have
$L(b)=m-2\rho_2$, and $L(h)=L(k)=0$. Therefore
\[
 4c+m-2\rho_2=L(gb)=\lambda-(m-2\rho_2)-1,
\]
that is, $4(c-\rho_2)=\lambda-1-2m=0$.
\end{proof}

Propositions \ref{prop:IVc} and \ref{prop:c} prove Theorem~\ref{thm:IV}. In the notation of \cite[(5.2)]{NS},
where $f\equiv A_F\cdot[x,y]$ modulo the second derived group, one has $c(f)=-A_F(-1,1)$: on $E^{\ab}$ conjugation
by $x$ exchanges the last two coordinates, $y$ acts trivially, and $[x,y]$ has class $(0,-1,1)$. So
Proposition~\ref{prop:c} is the equality $\rho_2=-A_F(-1,1)$ on all of $\GT$, which Nakamura and Schneps prove
under $(\mathrm{III}')$ \cite[Proposition 5.3]{NS}.

\section{Normalization and the group \texorpdfstring{$\Lambda$}{Lambda}}\label{sec:Lambda}

\begin{proof}[Proof of Theorem~\ref{thm:Lambda}]
Let $F\in\GT$. Choose $\sigma_0\in\GQ$ with cyclotomic character $\lambda_F$; then $F_0=F\sigma_0^{-1}$ has
$\lambda=1$, and $\rho_2(F_0)\in2\Zh$ by Lemma~\ref{lem:rho}(c). On the Galois group of $\Q^{\ab}$ the Kummer
cocycle $\kappa_2$ is a homomorphism with image $2\Zh$: the image is a closed subgroup, it lies in $n\Zh$ exactly
when $2^{1/n}\in\Q^{\ab}$, and this happens for $n=1,2$ only, because for $n>2$ the field $\Q(2^{1/n})$ is not
normal over $\Q$. So there is $\sigma_1$ fixing $\Q^{\ab}$ with $\kappa_2(\sigma_1)=\rho_2(F_0)$, and
$F_*=F_0\sigma_1^{-1}$ is normalized by Lemma~\ref{lem:rho}(b),(d).

Let $F=(1,f)$ be normalized. By Theorem~\ref{thm:IV}, $f(u,v^4)=f(u^2,v^2)$ in $\Bh_3$; exchanging $u$ and $v$ and
using (I), also $f(u^4,v)=f(u^2,v^2)$. Relation (R) of \cite[p.~4]{HLS} is the equation $\Pi=1$ in $\Gh_1^2$, the
completed mapping class group of the torus with two boundary circles, where
\[
 \Pi=f(e_3,a)f(b^2,c^2)f(e_2,e_3)f(e_1,e_2)f(a^2,b^2)f(c,e_1),
\]
$a,b,c$ are the twists along a chain of three curves, $e_1=(ab)^6$, $e_3=(bc)^6$ and
$e_2=cbab^{-1}c^{-1}$ \cite[p.~659]{S}. Read $\Pi$ in $\Bh_4$. Schneps's computation \cite[p.~670]{S} shows that
its image in $\Bh_4$ modulo the centre is trivial: the two forms of (IV) just written turn the first, third,
fourth and sixth factors into values of $f$ on pure braids, the two middle factors combine by (II), and the result
is (III). So $\Pi$ is a power $\Omega^n$ of the central element $\Omega=(abc)^4$. But $\Pi$ lies in the closed
commutator subgroup, and $\Omega$ has degree $12$ in $\Bh_4^{\ab}=\Zh$; so $n=0$ and $\Pi=1$ in $\Bh_4$. The
homomorphism $\Bh_4\to\Gh_1^2$ sending $a,b,c$ to the three twists gives (R). Hence $f\in\Lambda$.
\end{proof}

\section{The character \texorpdfstring{$\delta$}{delta}}\label{sec:delta}

\subsection*{Level twelve}
Let $U=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$,
$L=\left(\begin{smallmatrix}1&0\\-1&1\end{smallmatrix}\right)$, $S_0=ULU=\left(\begin{smallmatrix}0&1\\-1&0
\end{smallmatrix}\right)$, $R_+=UL$ and $R_0=-R_+$; so $R_+^3=-I$. For a ring $A$, $u\mapsto U$, $v\mapsto L$
defines $\tilde q_A:\Bh_3\to\SL_2(A)$ when $\SL_2(A)$ is profinite. We write $\tilde q$ for $A=\Z/12$ and
$q:\Bh\to\PSL_2(\Z/12)=\SL_2(\Z/12)/\{\pm I\}$ for the induced map. On the free group $\Fh$ let
$q_{12}:\Fh\to\SL_2(\Z/12)$ be $x\mapsto U^2$, $y\mapsto L^2$, and $E_{12}$ its image.

\begin{lemma}\label{lem:E}
\textup{(a)} Under $\Z/12=\Z/4\times\Z/3$, $E_{12}=V_4\times\SL_2(\F_3)$, where $V_4=\{I,U^2,L^2,U^2L^2\}$ modulo
$4$ is a four-group; $E_{12}$ does not contain $-I$, so it maps injectively to $\PSL_2(\Z/12)$.
\textup{(b)} The elements of $E_{12}$ whose class commutes with that of $R_+$ form
$\{I\}\times(\langle-I\rangle\times\langle R_0\rangle)$.
\textup{(c)} Those whose class commutes with that of $S_0$ form $\{I,U^2L^2\}\times\langle S_0\rangle$.
\end{lemma}

\begin{proof}
(a) Modulo $4$ the matrices $U^2,L^2$ commute and have order two; modulo $3$ they are $U^{-1},L^{-1}$, which
generate $\SL_2(\F_3)$. The cube of $(U^2,U^{-1})$ is $(U^2,I)$, so $E_{12}$ is the full product. No element of
$V_4$ is $-I$. (b) Let $(g_4,g_3)$ conjugate $R_+$ to $\pm R_+$. The sign is $+$, because $R_+$ has trace $1$,
which is not $-1$ modulo $4$. Conjugation by $R_+$ permutes the three nontrivial elements of $V_4$ cyclically up
to sign, so $g_4=I$; and the centralizer of $R_+$ in $\SL_2(\F_3)$ is $\langle R_+\rangle$. (c) Conjugation by
$S_0$ exchanges $U^2$ and $L^2$, so $g_4S_0g_4^{-1}$ is $S_0$ or $U^2L^2S_0$; the latter is not $-S_0$. So the
sign is $+$, $g_4\in\{I,U^2L^2\}$, and $g_3$ lies in the centralizer $\langle S_0\rangle$ of $S_0$ in
$\SL_2(\F_3)$.
\end{proof}

\begin{lemma}\label{lem:shear}
Let $F\in\GTz$ with $\lambda_F=1$. There is a unique $t_F\in\Z/12$ with
$\tilde q\circ\Phi_F=\Ad(U^{t_F})\circ\tilde q$ on $\Bh_3$. The map $F\mapsto t_F$ is a continuous homomorphism,
$t_F\equiv0\bmod4$, and $t_F\equiv-\rho_2(F)\bmod3$.
\end{lemma}

\begin{proof}
Let $\ell\in\{2,3\}$ and $M=\tilde q_{\Z_\ell}(\Phi_F(v))$. Then $M$ is conjugate to $L$, so it has trace $2$, and
$UMU=MUM$. Writing $M=\left(\begin{smallmatrix}\alpha&\beta\\\gamma&\delta\end{smallmatrix}\right)$, the lower left
entries give $\gamma(1+\gamma)=0$. If $\gamma=0$ then $M$ is a power of $U$ and the image of
$\tilde q_{\Z_\ell}\circ\Phi_F$ is abelian, which is false since $\Phi_F$ is surjective. So $\gamma=-1$, the upper
left entries give $\beta=(\alpha-1)^2$, and $M=U^tLU^{-t}$ with $t=1-\alpha$. As $U^t$ commutes with $U$, this
proves the existence of $t_F$; it is unique because a power of $U$ commuting with $L$ is trivial; additivity
follows. Modulo $4$ the element $q_{12}(f)$ lies in the commutator subgroup of $V_4$, which is trivial; so
$M\equiv L$ and $t\equiv0$. Modulo $3$: apply $q$ to $\Phi_F(s)=\beta s\beta^{-1}$. In $\PSL_2(\F_3)=A_4$ the
element $U^{-t}q(\beta)$ centralizes the involution $q(s)$, so it lies in the four-group, the image of the
quaternion group $Q_8\subset\SL_2(\F_3)$. In $\SL_2(\F_3)/Q_8=\Z/3$ the classes of $U$ and $L=S_0US_0^{-1}$ are
equal, say to $1$; so $q_{12}(\beta)$, with $[\beta]=(-\rho_2,-\rho_2)$, has class $-4\rho_2=-\rho_2$, and
$-t-\rho_2=0$.
\end{proof}

\begin{definition}\label{def:delta}
$H_0=\{F\in\GTz:\lambda_F=1,\ t_F=0\}$. For $F\in H_0$ we have $q\circ\Phi_F=q$ on $\Bh$ and
$q_{12}\circ\Phi_F=q_{12}$ on $\Fh$ (Lemma~\ref{lem:E}(a)). So $q_{12}(A_F)$ and $q_{12}(\beta_F)$ lie in the groups
of Lemma~\ref{lem:E}(b),(c). Define $a_3(F),a_2(F)\in\F_2$ by
\[
 q_{12}(A_F)\bmod3\in(-I)^{a_3(F)}\langle R_0\rangle,\qquad
 q_{12}(\beta_F)\bmod3\in S_0^{a_2(F)}\langle-I\rangle,
\]
and $\delta=a_2+a_3$.
\end{definition}

By Lemma~\ref{lem:frames} and the invariance of $q_{12}$, the maps $F\mapsto q_{12}(A_F)$ and
$F\mapsto q_{12}(\beta_F)$ are homomorphisms from $H_0$ to abelian groups. So $a_2,a_3,\delta$ are continuous
characters of $H_0$, a closed subgroup of index $1$ or $3$ in $\{\lambda=1\}$. By Lemma~\ref{lem:shear},
$\Lambda_0\subset H_0$.

\subsection*{The lattice of the group $(2,3,6)$}
Let $\omega=e^{2\pi i/3}$, $\zeta=e^{2\pi i/6}$, $\mathcal L=\Z[\omega]$, and let $\mathcal L\rtimes\mu_6$ be the
group of the maps $(t,\xi):w\mapsto\xi w+t$ of $\mathbf C$. The assignment $u\mapsto(0,\zeta)$, $v\mapsto(1,\zeta)$
defines a surjection $\pi_6:B\to\mathcal L\rtimes\mu_6$ whose kernel is the second derived group $B''$; it maps
$B'$ onto $\mathcal L$. One computes $\pi_6(s)=(\zeta,-1)$, $\pi_6(x)=(0,\omega)$, $\pi_6(y)=(1+\zeta,\omega)$; so
$\pi_6(F)\subset(1-\omega)\mathcal L\rtimes\langle\omega\rangle$ and $\pi_6(F')\subset3\mathcal L$.

\begin{lemma}\label{lem:unit}
Let $F\in H_0$. Then $\Phi_F$ acts on $\Bh'^{\,\ab}=\widehat{\mathcal L}$ as multiplication by a unit $\nu_F$ of
$\Zh[\omega]$ with
\[
 \nu_F\equiv1\bmod3,\qquad \nu_F\equiv(-1)^{a_2(F)}\bmod4 .
\]
\end{lemma}

\begin{proof}
$\Phi_F$ preserves the closure of $B''$ and fixes $u$; the induced automorphism of
$\widehat{\mathcal L}\rtimes\mu_6$ fixes $(0,\zeta)$, so it is $(t,\xi)\mapsto(\nu t,\xi)$ for a unit $\nu$.
With $\pi_6(f)=(\phi,1)$, $\phi\in3\widehat{\mathcal L}$, the image of $\Phi_F(v)=f^{-1}vf$ is
$(1+(\zeta-1)\phi,\zeta)$; so $\nu=1+\omega\phi\equiv1\bmod3$. Let $\pi_6(\beta_F)=(b,\omega^j)$. Conjugating
$(\zeta,-1)$ by it gives $(2b+\omega^j\zeta,-1)$, which must be $(\nu\zeta,-1)$: $2b=(\nu-\omega^j)\zeta$. The
map $q\bmod3:\Bh\to\PSL_2(\F_3)=A_4$ kills $B''$, so it factors through a surjection
$\kappa:\widehat{\mathcal L}\rtimes\mu_6\to A_4$; it maps $\widehat{\mathcal L}$ onto the normal four-group of $A_4$, so it kills $2\widehat{\mathcal L}$, and
$\kappa(0,-1)=q(u^{3})=1$. As $2\widehat{\mathcal L}\rtimes\{\pm1\}$ has index $12$, it is the kernel of
$\kappa$. By definition of
$a_2$, $q(\beta_F)=q(s)^{a_2}$ modulo $3$, that is, $\kappa(b,\omega^j)=\kappa(\zeta,-1)^{a_2}=\kappa(a_2\zeta,1)$.
Hence $j=0$ and $b\equiv a_2\zeta\bmod2$, and $\nu=1+2b/\zeta\equiv1+2a_2\bmod4$.
\end{proof}

\section{Normalized elements and mapping class groups of genus one}\label{sec:genusone}

Let $f\in\Lambda$. For a surface $\Sigma$ with marked points and two pants decompositions $P,Q$, choose a path of
A-moves and S-moves from $P$ to $Q$, the $i$-th replacing a curve with twist $b_i$ by one with twist $c_i$, and let
\[
 W_f(P,Q)=\prod_i f(b_i^{\epsilon_i},c_i^{\epsilon_i})^{-1}\in\Gh(\Sigma)_{\rm pure},
\]
the product taken in the order of the path, with $\epsilon_i=1$ for an A-move and $2$ for an S-move. By
\cite[Theorem 2 and Lemma 6]{HLS} this is independent of the path: the cycles that generate the relations give
the unit element, by (I), (II), (III) and (R). Their automorphism is $F_P(b)=WbW^{-1}$ for a twist $b$ along a
curve of $Q$, with $W=W_f(P,Q)$ \cite[formula (3)]{HLS}. Clearly $W_f(P,Q)W_f(Q,Q')=W_f(P,Q')$ and
$W_f(gP,gQ)=gW_f(P,Q)g^{-1}$ for every mapping class $g$, pure or not.

\begin{lemma}\label{lem:mixed}
Let $\Gamma$ be the mapping class group of $\Sigma$, with all permutations of the marked points allowed.
\begin{itemize}
\item[(a)] $\alpha_P(g)=W_f(P,gP)\,g$ defines a homomorphism $\Gamma\to\widehat\Gamma$, which extends to an
automorphism $\alpha_P$ of $\widehat\Gamma$. It induces the identity on permutations, restricts to $F_P$ on the
pure subgroup, and $\alpha_Q=\Ad(W_f(P,Q)^{-1})\alpha_P$.
\item[(b)] Let $p$ be the map forgetting a marked point, defined on its stabilizer, with stable target. Then
$p\circ\alpha_P=\alpha_{pP}\circ p$, where $pP$ is the image of $P$.
\item[(c)] In genus one with $n\ge1$ marked points, let $\per:\widehat\Gamma\to\SL_2(\Zh)$ be the action on the
homology of the closed torus. There is $\bar\eta\in\GL_2(\Zh)$ with
$\per(\alpha_P(g))=\bar\eta\,\per(g)\,\bar\eta^{-1}$ for all $g$. Moreover $\alpha_P$, extended by \textup{(b)} to
the group with one more marked point, maps each loop around a puncture, in the fundamental group $\widehat\Pi$ of
the punctured torus, to a $\widehat\Pi$-conjugate of itself.
\end{itemize}
\end{lemma}

\begin{proof}
(a) The two properties of $W_f$ give $\alpha_P(g)\alpha_P(g')=\alpha_P(gg')$. A homomorphism to a profinite
group extends to the completion. On a twist $T$ along a curve of $Q$, $W_f(P,TP)=W_f(P,Q)\,TW_f(Q,P)T^{-1}$, so
$\alpha_P(T)=W_f(P,Q)TW_f(P,Q)^{-1}=F_P(T)$. The extension is an automorphism because it is one on the open pure
subgroup \cite[Theorem 4]{HLS} and the identity on the quotient. (b) The image of a pants decomposition, after
deleting inessential curves and identifying parallel ones, is a pants decomposition. A move not involving the
forgotten point keeps its type and its weight. An A-move in a four-holed sphere one of whose holes is the
forgotten point has both curves mapped to boundary curves of one pair of pants; their twists commute, the weight
dies because $f$ is a commutator word, and the two decompositions have the same image. An S-move is supported in a
one-holed torus, which survives since the target is stable. So $p(W_f(P,Q))=W_f(pP,pQ)$. (c) Add a marked
point $*$. The kernel of forgetting $*$ is $\Pi=\pi_1(\Sigma,*)$, a free group, and it has its full profinite
topology in the larger group, by (F). By (b), $\alpha_P$ lifts to an automorphism of the larger completed group
that preserves $\widehat\Pi$; let $\eta$ be its restriction. Then $\alpha_P(g)$ acts on $\widehat\Pi$ by
$\eta\circ g\circ\eta^{-1}$, up to inner automorphisms. The loop $C_i$ around the $i$-th puncture is, as a mapping
class, the twist along the curve surrounding that puncture and $*$; by (a), $\eta(C_i)=WC_iW^{-1}$ with $W$ pure.
Discrete pure classes map $C_i$ to $\Pi$-conjugates of itself; the set of $\widehat\Pi$-conjugates is closed, so
the same holds for $W$. Hence $\eta$ preserves the kernel of $\widehat\Pi\to H_1(T,\Zh)$, and $\bar\eta$ is the
induced map.
\end{proof}

\begin{lemma}\label{lem:lowgenus}
Let $F=(1,f)$ be normalized.
\textup{(a)} On $\Gh_{1,1}=\Bh_3/\overline{\langle(uv)^6\rangle}$, with $P$ the curve of $u$, $\alpha_P=\Phi_F$.
\textup{(b)} On $\Gh_{1,2}=\Bh_4/\overline{\langle\Omega\rangle}$, with $a,b,c$ the twists along a chain and
$P=\{a,c\}$, $\alpha_P=\Ad(g)\circ A_F$ with $g=f((ab)^3,c^2)$.
\end{lemma}

\begin{proof}
(a) The curve of $v$ is obtained by one S-move, of weight $f(u^2,v^2)^{-1}$. (b) Put $\omega_3=(ab)^3$ and
$e_1=\omega_3^2$, the twist along the boundary of a neighbourhood of the first two curves. The path
$\{a,c\}\to\{a,e_1\}\to\{b,e_1\}$ consists of an A-move and an S-move, so $\alpha_P$ fixes $a,c$ and conjugates $b$
by $W=f(c,e_1)^{-1}f(a^2,b^2)^{-1}$. In $B_4$ one has $(\omega_3c)^2=\Omega a^2=(c\omega_3)^2$: indeed
$\Omega=\omega_3\cdot cba^2bc$ and $\omega_3=ba^2ba^2$. So $u\mapsto c$, $v^2\mapsto\omega_3$ defines a homomorphism
$J\to B_4$, and the normalized relation (IV) gives $f(c,e_1)=f(c^2,\omega_3)$. On the other hand
$A_F(c)=g'^{-1}cg'$ with $g'=f(ba^2b,c^2)$; since $ba^2b=\omega_3a^{-2}$ and $a$ commutes with $\omega_3$ and $c$,
$g'=f(\omega_3,c^2)=g$, and $g$ commutes with $a$. Thus $g=f(c,e_1)^{-1}$, and $\Ad(g)A_F$ fixes $a$ and $c$ and
conjugates $b$ by $gf(a^2,b^2)^{-1}=W$.
\end{proof}

\section{The hexagonal self-similarity}\label{sec:H}

Let $q:\Gh_{1,2}\to\Gh_{1,1}$ forget the second point; on generators $(a,b,c)\mapsto(u,v,u)$. Its kernel is
$\widehat K$, where $K=\pi_1(E\setminus O)$ is free on $\xi_1=ca^{-1}$ and $\xi_2=abac^{-1}b^{-1}a^{-1}$, with its
full topology, by (F); on $K^{\ab}=\Z^2$ the elements $a,c$ act by $U$ and $b$ by $L$. Let
$G_3=q^{-1}(\langle uv\rangle)$; the image of $uv$ in $\Gh_{1,1}$ has order six.

\begin{proposition}\label{prop:H}
Let $F=(1,f)$ be normalized, and let $\tilde A=A_F(a^2,b^2)\in\Gh_{1,2}$ be the frame of Lemma~\ref{lem:frames}
evaluated at $a^2,b^2$. Then $\Psi=\Ad(\tilde A^{-1})\circ A_F$ preserves $G_3$, and there are an isomorphism
$\varphi:\Bh\to G_3$ with $\varphi(\overline{B'})=\widehat K$, induced by an isomorphism of discrete groups, and an
element $h\in G_3$ such that
\[
 \Psi\circ\varphi=\Ad(h)\circ\varphi\circ\Phi_F .
\]
\end{proposition}

\begin{proof}
\emph{Step 1: the points of order three.} Let $T=\mathbf R^2/\Z^2$ with the nine points of $T[3]$ marked,
$\Gamma=\Gamma_{1,[9]}$, $P_1=\Gamma_{1,9}$, and $H=T[3]\subset\Gamma$ acting by translations. Fix a pants
decomposition and let $\alpha=\alpha_P$ on $\widehat\Gamma$ (Lemma~\ref{lem:mixed}). By Lemma~\ref{lem:BZ}(a) with
$p=3$ there are $e\in\widehat{P_1}$ and $h\mapsto h'$ with $\alpha(h)=eh'e^{-1}$, $h'\in P_1h$. By
Lemma~\ref{lem:mixed}(c), $\per(h')$ is conjugate to $\per(h)=1$. The group $\{h'\}$ acts conformally on a complex
torus $T'$ with nine marked points \cite{K}, trivially on homology, hence by translations, and simply transitively
on the marked points; so, moving the origin, the point labelled $h$ is $\psi(h)$ for an isomorphism
$\psi:H\to T'[3]$, and $h'$ is the translation by $\psi(h)$, transported by the marking $m:T\to T'$. Choose an
oriented linear isomorphism $\ell:T\to T'$; then $\ell^{-1}\psi$ is given by a matrix $D\in\GL_2(\F_3)$. Let
$A\in\GL_2(\Z)$ lift $D$, with $\det A=\varepsilon=\pm1$. Then $g=m^{-1}\ell A$ fixes every marked point, has
orientation $\varepsilon$, and $h'=ghg^{-1}$.

We claim $\varepsilon=1$. Let $\widehat\Pi$ be the completed fundamental group of $T\setminus T[3]$ and
$\eta$ as in Lemma~\ref{lem:mixed}(c). The outer automorphism $\theta$ of $\widehat\Pi$ induced by $\eta^{-1}eg$
commutes with the outer action of each $h\in H$. The quotient of $T\setminus T[3]$ by $H$ is a once-punctured
torus, with fundamental group free on two generators $A_1,B_1$ and $\Pi$ the kernel of its abelianization modulo
$3$. Conjugation embeds its completion in $\Aut(\widehat\Pi)$ as the preimage of the outer action of $H$, so
$\theta$ extends to an automorphism $\Theta$ of this free profinite group of rank two, inducing the identity on
$H$. A loop around the puncture lies in $\Pi$ and is one of the nine puncture loops of $T\setminus T[3]$; by
Lemma~\ref{lem:mixed}(c) and the orientation of $g$, $\Theta$ maps it to a conjugate of its $\varepsilon$-th
power. In the quotient of class two this loop is $[A_1,B_1]$, which $\Theta$ raises to the power $\det\Theta^{\ab}$.
So $\varepsilon=\det\Theta^{\ab}\equiv1\bmod3$, and $\varepsilon=1$.

Hence $c_1=(eg)^{-1}$ is pure and $\alpha'=\Ad(c_1)\circ\alpha$ fixes $H$ pointwise. The normalizer of $H$ in
$\Gamma$ is $H\rtimes\SL_2(\Z)$, the affine maps; its subgroup $\mathcal N_0=\SL_2(\Z)$ fixing the origin is mapped
isomorphically to $\Gamma_{1,1}$ by forgetting the eight other points, so its closure $\overline{\mathcal N_0}$ is
$\Gh_{1,1}$. By Lemma~\ref{lem:BZ}(b), $\alpha'$ preserves $N_{\widehat\Gamma}(H)=H\overline{\mathcal N_0}$, and it
preserves the stabilizer of the origin; so it preserves $\overline{\mathcal N_0}$. By Lemmas
\ref{lem:mixed}(b) and \ref{lem:lowgenus}(a),
\[
 \alpha'|_{\overline{\mathcal N_0}}=\Ad(c_2)\circ\Phi_F\quad\text{on }\Gh_{1,1},\qquad c_2\in\Gh_{1,1}.
\]
In particular $\alpha'$ fixes the central involution $\iota=-1$ of $\overline{\mathcal N_0}$.

\emph{Step 2: the quotient by $\iota$.} Let $C=C_\Gamma(\iota)$. The quotient $S=T/\iota$ is a sphere with four
branch points $b_0,\dots,b_3$, the images of $T[2]$, with $b_0$ the image of the origin, and four more marked
points $t_1,\dots,t_4$, the images of the pairs $\pm t$ of points of order three. By Birman and Hilden \cite{BH},
$C/\langle\iota\rangle$ is the group $\mathcal D$ of mapping classes of $S$ that fix $b_0$ and preserve
$\{b_1,b_2,b_3\}$ and $\{t_1,\dots,t_4\}$. We claim
\[
 C_{\widehat\Gamma}(\iota)=\overline C\cong\widehat C,\qquad \widehat C/\langle\iota\rangle=\widehat{\mathcal D}.
\]
The first equality is Lemma~\ref{lem:BZ}(b). For the second, mark also the three points of
$T[2]\setminus0$: let $\Gamma^+=\Gamma_{1,[9]+[3]}$ and $C^+=C_{\Gamma^+}(\iota)$. Forgetting the three points
maps $C^+$ isomorphically to $C$, since a homeomorphism commuting with $\iota$ preserves its fixed points
\cite{BH}. Now
$T$ minus the twelve points is an unramified double cover of $S$ minus eight points; let $\Pi^+\subset\Phi$ be
their fundamental groups. The completion of $\Gamma_{0,[8]}$ acts faithfully on $\widehat\Phi$ by outer
automorphisms: for the pure group this is Asada's theorem in genus zero \cite{As}, and an element with a nontrivial
permutation moves the conjugacy classes of the puncture loops. Hence so does $\widehat{\mathcal D}$. If $z\in\widehat{C^+}$ acts trivially on
$\widehat{\Pi^+}$, its image in $\widehat{\mathcal D}$ is represented by an automorphism of $\widehat\Phi$ that is
the identity on the open subgroup $\widehat{\Pi^+}$; such an automorphism is the identity, because the centralizer
of an open subgroup of a nonabelian free profinite group is trivial. So $z\in\langle\iota\rangle$, and $z=1$
because $\iota$ permutes the punctures. Thus $\widehat{C^+}$ embeds in $\widehat{\Gamma^+}$. Finally the kernel
$\widehat{K_3}$ of $\widehat{\Gamma^+}\to\widehat\Gamma$ is the completion of the fundamental group $K_3$ of the
space of three unordered points of $T\setminus T[3]$, by (F) applied to the three successive point-pushing
kernels for ordered points and passage to a subgroup of finite index; the discrete centralizer of $\iota$ in $K_3$ is
trivial, so by Lemma~\ref{lem:BZ}(b), applied to $K_3\rtimes\langle\iota\rangle$, its centralizer in
$\widehat{K_3}$ is trivial. Hence $\widehat{C^+}\to\overline C$ is injective, which proves the claim; the last
equality is right exactness of completion.

So $\alpha'$ induces an automorphism $\delta_8$ of $\widehat{\mathcal D}$. The pure subgroup $\Gamma_{0,8}$ of
$\mathcal D$ is the image of the classes in $C$ that fix each pair $\pm t$ and act trivially on $T[2]$. By
Lemma~\ref{lem:mixed}(a),(c), $\alpha'$ preserves the closure of this group, and $\delta_8$ acts on
$\mathcal D/\Gamma_{0,8}=\mathfrak S_{\{b_1,b_2,b_3\}}\times\mathfrak S_{\{t_j\}}$ by conjugation by a permutation
$\sigma_2$ of $b_1,b_2,b_3$.

\emph{Step 3: the parameter.} By Hoshi, Minamide and Mochizuki
\cite[Corollary C; Corollary 2.8 in the body]{HMM}, for the curve of type $(g,r)=(0,3)$ and $n\ge2$ the outer
automorphism group of the profinite group $\Pi_n=\Gh_{0,n+3}$ is $\GT\times\mathfrak S_{n+3}$. With $n=5$:
$\Out(\Gh_{0,8})=\GT\times\mathfrak S_8$, the first factor acting by $A_{F'}$ and the second by permutations of the
marked points. That this decomposition is compatible with forgetting points is not part of their statement; it
follows from (B3). Let $(F',\sigma)$ be the class of
$\delta_8|\Gh_{0,8}$. Conjugation by an element of $\widehat{\mathcal D}$ with permutation $\pi$ has class $(1,\pi)$;
comparing with its image under $\delta_8$ gives $\sigma\pi\sigma^{-1}=\sigma_2\pi\sigma_2^{-1}$ for all $\pi$ in
$\mathfrak S_3\times\mathfrak S_4$, whose centralizer in $\mathfrak S_8$ is trivial. So $\sigma=\sigma_2$. To find
$F'$, fix $j$ and forget the points $t_i$, $i\ne j$. On the torus this is forgetting all marked points except the
pair $\pm t_j$, which lands in $\Gamma_{1,[2]}=\Gamma_{1,2}\times\langle\iota\rangle$; and
$\Gamma_{1,[2]}/\langle\iota\rangle=\Gamma_{1,2}=B_4/\langle\Omega\rangle$ is the group of classes of $S$ fixing
$t_j$ and preserving the set of branch points, with pure subgroup $\Gamma_{0,5}$ \cite{BH}. By Lemmas
\ref{lem:mixed}(b) and \ref{lem:lowgenus}(b), $\alpha'$ induces on $\Gh_{1,2}$ the automorphism $A_F$ up to an
inner automorphism; so the class of the induced automorphism of $\Gh_{0,5}$ is $(F,\pi)$ for some $\pi$. It is also
$(F',\sigma_2)$. So $F'=F$.

\emph{Step 4: forgetting the branch points and taking the double cover.} Let $\mathcal D_5$ be the group of
classes of $S$ fixing $b_0$ and preserving $\{t_1,\dots,t_4\}$; it is $B_4/\langle\Omega\rangle$, the braids of
the $t_j$ in the disc $S\setminus b_0$, and its pure subgroup is $\Gamma_{0,5}$. By Step 3, $\delta_8$ preserves the
kernel of $\Gh_{0,8}\to\Gh_{0,5}$ and induces there the class $(F,1)$. An element of $\widehat{\mathcal D_5}$
that centralizes $\Gh_{0,5}$ is trivial: its permutation is trivial by \cite{HMM}, and $\Gh_{0,5}$ has trivial
centre. It follows that $\delta_8$ maps the kernel of $\widehat{\mathcal D}\to\widehat{\mathcal D_5}$ into itself
(the image of an element $k$ of the kernel commutes with the image of $\Gh_{0,8}$), that it induces an automorphism
$\delta_5$ of $\widehat{\mathcal D_5}$, and that $\delta_5=\Ad(c_3)\circ A_F$: two automorphisms that agree on
$\Gh_{0,5}$ agree. Let $E'\to S$ be the double cover branched at $t_1,\dots,t_4$, and $O',P'$ the points above
$b_0$. By \cite{BH}, lifting classes so as to fix $O'$ and $P'$ identifies $\mathcal D_5$ with
$\Gamma_{1,2}$, the generators of $B_4$ becoming the twists $a,b,c$ along a chain.

\emph{Step 5: the composite map.} The composite
$\mathcal N_0\subset C\to\mathcal D\to\mathcal D_5=\Gamma_{1,2}$ kills $\iota$ and defines $\varphi:B\to\Gamma_{1,2}$,
and by construction $\delta_5\circ\varphi=\varphi\circ(\alpha'|_{\overline{\mathcal N_0}})$ on $\Bh$. It is the map
on orbifold fundamental groups induced by the map of moduli $(E,O)\mapsto(E';O',P')$. For
$E:y^2=x^3+a_4x+a_6$, the points $t_j$ are the roots of the $3$-division polynomial
$3x^4+6a_4x^2+12a_6x-a_4^2$, the curve $E'$ is $t^2=x^4+2a_4x^2+4a_6x-a_4^2/3$, and with
$X=(t+x^2+a_4)/2$, $Z=X-a_4/3$, $Y=Xx+a_6/2$ one finds
\[
 Y^2=Z^3+\tfrac1{108}(4a_4^3+27a_6^2),\qquad O'=\infty,\quad P'=(-a_4/3,\,-a_6/2).
\]
So $E'$ is always the curve $E_0:Y^2=Z^3+1$ up to isomorphism, and $(E,O)\mapsto P'$ identifies the moduli of
elliptic curves up to $\pm1$ with the quotient of $E_0\setminus O'$ by $\mu_6=\Aut(E_0)$. This quotient is the fibre
of the moduli of two-pointed curves over the point $E_0$. Therefore $\varphi$ is injective, its image is the
preimage under $q$ of a cyclic subgroup of order six of $\Gamma_{1,1}$, which after conjugation is
$\langle uv\rangle$, and $\varphi(B')=K$. Passing to completions, $\varphi:\Bh\to G_3$ is an isomorphism.

\emph{Step 6: the conjugator.} By Steps 1, 4 and 5, $A_F\circ\varphi=\Ad(h_0)\circ\varphi\circ\Phi_F$ for some
$h_0\in\Gh_{1,2}$. In $\Bh_3$ we have $\Phi_F(uv)=\tilde A_3(uv)\tilde A_3^{-1}$ with $\tilde A_3=A_F(u^2,v^2)$,
because both sides agree modulo the centre and in $\Bh_3^{\ab}$. The restriction of $A_F$ to
$\overline{\langle a,b\rangle}=\Bh_3$ is $\Phi_F$, so $\Psi$ fixes $ab$. Also $q\circ A_F=\Phi_F\circ q$, since
$q(f(ba^2b,c^2))=f((uv)^3u^{-2},u^2)=1$. So $\Psi$ preserves $\widehat K$ and $G_3$, and
$\Psi\varphi=\Ad(h)\varphi\Phi_F$ with $h=\tilde A^{-1}h_0$. Apply $q$: since $\Phi_F$ fixes $\tau$, the element
$q(h)$ centralizes $q(\varphi(\Bh))=\langle uv\rangle$. Modulo the central involution
$(uv)^3$, the group $\Gh_{1,1}$ is $\Bh=\widehat{C_2}\amalg\widehat{C_3}$ and $uv$ generates the factor of order
three, whose centralizer is that factor \cite{HR}; the preimage of this factor in $\Gh_{1,1}$ is
$\langle uv\rangle$. So $q(h)\in\langle uv\rangle$ and $h\in G_3$.
\end{proof}

\section{Proof of Theorem~\ref{thm:delta}}\label{sec:proof}

Let $F$ be normalized; then $F\in H_0$. We compute the action of the two sides of Proposition~\ref{prop:H} on
abelianizations modulo $12$.

\emph{The right side.} $\varphi$ induces an isomorphism $C:\widehat{\mathcal L}=\Bh'^{\,\ab}\to\widehat K^{\ab}$, and
$C\zeta C^{-1}$ is the action of $\varphi(\tau)$, which is $R_+^{\pm1}$. By Lemma~\ref{lem:unit},
$\varphi\Phi_F\varphi^{-1}$ acts on $\widehat K^{\ab}/12$ by $C\nu_FC^{-1}$, which is $(-1)^{a_2(F)}I$ modulo $4$ and
$I$ modulo $3$. The element $h\in G_3$ acts by $R_+^k$ for some $k\in\Z/6$.

\emph{The left side.} For every $g\in\Gh_{1,2}$ the action of $A_F(g)$ on $\widehat K^{\ab}/12$ is
$\tilde q(\Phi_F(q(g)))=\tilde q(q(g))$, because $t_F=0$. So the action $N$ of $A_F$ on $\widehat K^{\ab}/12$
commutes with $\SL_2(\Z/12)$ and is a scalar. Since $A_F(ca^{-1})=g^{-1}(ca^{-1})g$ with
$g=f(ba^2b,c^2)\in\widehat K$, $N$ fixes the class of $\xi_1$, and $N=I$. The element $\tilde A$ acts by
$A_F(U^2,L^2)=q_{12}(A_F)$. So $\Psi$ acts by $q_{12}(A_F)^{-1}$, which is $I$ modulo $4$ and lies in
$(-I)^{a_3(F)}\langle R_0\rangle$ modulo $3$ (Lemma~\ref{lem:E}(b)).

\emph{Comparison.} Modulo $4$: $I=R_+^k\cdot(-1)^{a_2}$. As $R_+$ has order six modulo $4$ and $R_+^3=-I$, this
gives $k\equiv3a_2\bmod6$. Modulo $3$: $q_{12}(A_F)^{-1}=R_+^k=(-1)^kR_0^k$. On the line fixed by $R_0$ the left
side acts by $(-1)^{a_3}$ and the right side by $(-1)^k=(-1)^{a_2}$. So $a_2(F)=a_3(F)$. \qed

\begin{remark}\label{rem:a3}
\emph{Where the two bits are read.} Let $F\in H_0$. By Lemma~\ref{lem:unit} the bit $a_2(F)$
is determined by the unit $\nu_F$, that is, by the action of $F$ on
$\widehat{\mathcal L}\rtimes\mu_6=\Bh/\overline{B''}$, the profinite triangle group $(2,3,6)$, which is metabelian.
The bit $a_3(F)$ is not read there, in the following sense.
\begin{itemize}
\item[(a)] $q_{12}(A_F)=(5I)^{a_3(F)}$, where $5I$ is $I$ modulo $4$ and $-I$ modulo $3$. Indeed
$\pi_6(r)=(\zeta,\omega)$, and the equation $A\,\pi_6(r)\,A^{-1}=(\nu_F\zeta,\omega)$ has in
$(1-\omega)\widehat{\mathcal L}\rtimes\langle\omega\rangle$ the one solution $A=((\nu_F-1)\zeta/(1-\omega),1)$,
which is therefore $\pi_6(A_F)$. As $\nu_F\equiv1\bmod2$, its image under the map $\kappa$ of the proof of
Lemma~\ref{lem:unit} is trivial, so $q_{12}(A_F)$ is $\pm I$ modulo $3$; and it is $I$ modulo $4$ by
Lemma~\ref{lem:E}(b).
\item[(b)] The second derived group of $E_{12}=V_4\times\SL_2(\F_3)$ is $\{I,5I\}$, because the derived group of
$\SL_2(\F_3)$ is the quaternion group, whose derived group is $\{\pm I\}$. So $a_3(F)=1$ exactly when $q_{12}(A_F)$
is the nontrivial element of the second derived group of $E_{12}$.
\item[(c)] In $\PSL_2(\Z/12)$ the normal subgroup generated by $q(u^6)$ has order $8$ and contains the class of
$5I$, and the quotient is $\PSL_2(\Z/6)$. Indeed $U^6$ is $U^2$ modulo $4$ and $I$ modulo $3$, and the conjugates of
$U^2$ generate the kernel of $\SL_2(\Z/4)\to\SL_2(\Z/2)$, which has order $8$ and contains $-I$. Now $\pi_6$
identifies the triangle group $\langle s,r\mid s^2,r^3,(sr)^6\rangle$ with $\mathcal L\rtimes\mu_6$, and $sr=u^{-1}$;
so $\overline{B''}$ is the closed normal subgroup of $\Bh$ generated by $u^6$, and every quotient of $\Bh$ through
which both $q$ and $\pi_6$ factor is a quotient of $\PSL_2(\Z/6)$, where the class of $5I$ is trivial.
\end{itemize}
So Theorem~\ref{thm:delta} compares a bit read in the metabelian quotient $\Bh/\overline{B''}$ with a bit read, by
(a) and (b), in a second derived group, at a level that by (c) the group $(2,3,6)$ does not reach; that level is
reached by the triangle group $(2,3,12)$, the quotient of $\Bh$ by the closed normal subgroup generated by $u^{12}$,
through which $q$ factors. This is why the proof of Theorem~\ref{thm:delta} does not stay in the group $(2,3,6)$ and
passes through genus one. Statements (a) and (b) are derived here from Lemmas \ref{lem:E} and \ref{lem:unit}; the
orders in (b) and (c) were also computed by machine.
\end{remark}

\section{Relation \texorpdfstring{$(\mathrm{III}')$}{(III')} and the questions of Lochak}\label{sec:IIIp}

\subsection*{Relation $(\mathrm{III}')$}
Place the five marked points on a circle, in their cyclic order. Let $\tau_1,\dots,\tau_4$ be the standard
generators of $\Gamma_{0,[5]}$, where $\tau_i$ exchanges the points $i$ and $i+1$ by a half twist along the arc of the
circle between them, and for $i\in\Z/5$ let $x_{i,i+1}\in\Gamma_{0,5}$ be the twist along the boundary of a
neighbourhood of the arc from $i$ to $i+1$; so $x_{i,i+1}=\tau_i^2$ for $i\le4$. In these terms the pentagon relation
(III) is
\begin{equation}\label{eq:pentagon}
 f(x_{34},x_{45})\,f(x_{51},x_{12})\,f(x_{23},x_{34})\,f(x_{45},x_{51})\,f(x_{12},x_{23})=1
 \qquad\text{in }\Gh_{0,5}
\end{equation}
\cite[\S1]{NS}. Let $M\subset\Gamma_{0,[5]}$ be the stabilizer of the fifth point. It is generated by
$\tau_1,\tau_2,\tau_3$ and is the quotient of $B_4$ by its centre, as in (B2), and in $M$
\[
 x_{45}=(\tau_1\tau_2)^3,\qquad x_{51}=(\tau_2\tau_3)^3,
\]
the twists along the curves surrounding the points $1,2,3$ and $2,3,4$ \cite[\S1]{NS}. For $F=(\lambda,f)\in\GTz$
let $g=g_F=\beta_F^{-1}\in\Fh_2$. By Lemma~\ref{lem:rho}(a), $f(x,y)=g(y,x)^{-1}g(x,y)$, and $g$ is the only element
of $\Fh_2$ with this property: if $g'$ is another one, then $c=g'g^{-1}$ satisfies $c(y,x)=c(x,y)$, so it is fixed
by $\vartheta=\Ad(s)$, and $C_{\Bh}(s)\cap\Fh=1$.

\begin{theorem}\label{thm:IIIp}
For every $F=(\lambda,f)\in\GT$,
\[
 f(\tau_1\tau_3,\tau_2^2)=g(x_{45},x_{51})\,f(x_{12},x_{23})\,f(x_{34},x_{45})\qquad\text{in }\Gh_{0,[5]}.
 \tag{III$'$}
\]
\end{theorem}

This is the relation of \cite[Theorem 1.1]{NS}, in their notation; they prove it for Galois elements. Furusho's
survey writes the same relation in $\Bh_5$ \cite[p.~191]{Fu}; we prove it in $\Gh_{0,[5]}$, where \cite{NS} state it
and define $\mathrm{I}\Gamma$.

\begin{proof}
Let $\varepsilon\in M$ be the image of $\Delta=\sigma_1\sigma_2\sigma_3\sigma_1\sigma_2\sigma_1\in B_4$. Since
$\Delta\sigma_i\Delta^{-1}=\sigma_{4-i}$ and $\Delta^2$ generates the centre of $B_4$, the element $\varepsilon$
has order two, and $\Ad(\varepsilon)$ exchanges $\tau_1$ and $\tau_3$ and fixes $\tau_2$. So it exchanges
$x_{12}$ and $x_{34}$, fixes $x_{23}$, and exchanges $x_{45}=(\tau_1\tau_2)^3$ and
$x_{51}=(\tau_2\tau_3)^3=(\tau_3\tau_2)^3$. Put the first four points at $-a,-b,b,a$ on the real line, with
$0<b<a$, and the fifth at $\infty$; then $\varepsilon$ is the class of the rotation $\iota:t\mapsto-t$.

\emph{Step 1: the right side commutes with $\varepsilon$.} Let $R$ be the right side of $(\mathrm{III}')$. Then
$\varepsilon R\varepsilon^{-1}=g(x_{51},x_{45})\,f(x_{34},x_{23})\,f(x_{12},x_{51})$. By relation (I) and the
property of $g$,
\[
 (\varepsilon R\varepsilon^{-1})^{-1}R
 =f(x_{51},x_{12})\,f(x_{23},x_{34})\,f(x_{45},x_{51})\,f(x_{12},x_{23})\,f(x_{34},x_{45}),
\]
which is conjugate to the left side of \eqref{eq:pentagon}, hence equal to $1$. This is the computation by which
\cite[\S1]{NS} deduce (III) from $(\mathrm{III}')$, read backwards.

\emph{Step 2: the centralizer.} Let $N$ be the centralizer of $\varepsilon$ in $\Gamma_{0,[5]}$ and
$N_1=N\cap\Gamma_{0,5}$. We use the theorem of Boggi and Zalesskii \cite[Theorem A\,(iii)]{BZ}: let $p$ be a prime
and $G$ a group of finite virtual $p$-cohomological type, that is, of finite virtual $p$-cohomological dimension
and with finite cohomology in every finite $\F_p[G]$-module; if the map from $G$ to its profinite completion
$\widehat G$ induces isomorphisms on the cohomology in every discrete $\F_p[[\widehat G]]$-module in all large
degrees, then for every finite $p$-subgroup $H$ of $G$ the centralizer of $H$ in $\widehat G$ is the closure of the
centralizer of $H$ in $G$. Take $p=2$, $G=\Gamma_{0,[5]}$ and $H=\langle\varepsilon\rangle$, of order two. The
hypotheses hold: $G$ is good, and its subgroup $\Gamma_{0,5}$ of finite index is torsion-free and an iterated
extension of free groups of finite rank, the kernel of forgetting a point being free of rank three and
$\Gamma_{0,4}$ free of rank two. (This is the case $\Gamma=\Gamma_{0,[5]}$, $P=\Gamma_{0,5}$ of
Lemma~\ref{lem:BZ}(b); here $H\cap P=1$ because $\varepsilon$ is not pure.) So the centralizer of $\varepsilon$ in
$\Gh_{0,[5]}$ is $\overline N$. Its intersection with the open subgroup $\Gh_{0,5}$ is $\overline{N_1}$. So
$R\in\overline{N_1}$. The left side
$L=f(\tau_1\tau_3,\tau_2^2)$ of $(\mathrm{III}')$ lies in $\overline N$, because $\tau_1\tau_3$ and $\tau_2$ commute
with $\varepsilon$. It is pure, because $f$ lies in the closed commutator subgroup of $\Fh_2$ and the permutations
of $\tau_1\tau_3$ and $\tau_2^2$ commute. So $L\in\overline{N_1}$ as well.

\emph{Step 3: forgetting the fifth point is injective on $\overline{N_1}$.} Let $p:M\to B$ be the map that forgets
the fifth point, followed by the quotient of $\Gamma_{0,[4]}$ by its normal four-group $V$; as in
Section~\ref{sec:IV}, $p(\tau_1)=p(\tau_3)=u$ and $p(\tau_2)=v$. Let $\gamma\in N_1$ with $p(\gamma)=1$. The image of
$\gamma$ in $\Gamma_{0,[4]}$ is pure and lies in $V$, so it is trivial. Hence $\gamma$ lies in the kernel of the
forgetting map, which consists of the classes $\mathrm{Push}(c)$ that push the fifth point along a loop
$c\in\Pi=\pi_1(\mathbf P^1\setminus\{\pm a,\pm b\},\infty)$, and $c\mapsto\mathrm{Push}(c)$ is injective \cite{Bi}.
Write $\gamma=\mathrm{Push}(c)$. Then $\gamma=\varepsilon\gamma\varepsilon^{-1}=\mathrm{Push}(\iota_*c)$, so
$\iota_*c=c$. The group $\Pi\rtimes\langle\iota_*\rangle$ is the orbifold fundamental group of the quotient of
$\mathbf P^1\setminus\{\pm a,\pm b\}$ by $\iota$, a sphere with two punctures and two cone points of order two; it
is a free product $C_2*C_2*\Z$. By the subgroup theorem of Kurosh \cite{Ku}, a subgroup of a free product is a free
product of a free group and of conjugates of subgroups of the factors. The centralizer of $\iota_*$ has $\iota_*$
in its centre, and a free product of two nontrivial groups has trivial centre; so the centralizer is a single one of
these groups, and as it contains an element of order two it is a conjugate of a factor of order two. So this
centralizer is $\{1,\iota_*\}$, which meets $\Pi$ trivially. Hence $c=1$ and $\gamma=1$: the map $p$ is injective
on $N_1$. Its image contains $p(\tau_1^2\tau_3^2)=x^2$,
$p(\tau_2^2)=y$ and $p(\tau_1\tau_3\tau_2^2\tau_3^{-1}\tau_1^{-1})=xyx^{-1}$, which generate a subgroup of index
two of $F$; so $p(N_1)$ has finite index in $B$. Consequently every subgroup $K$ of finite index of $N_1$ is the
preimage in $N_1$ of the subgroup $p(K)$ of finite index of $B$; as $p$ extends to a continuous map of the
completions, $K$ is open in the topology induced by $\Gh_{0,[5]}$. Hence $\overline{N_1}$ is the profinite completion of $N_1$, the closure of $p(N_1)$ in $\Bh$ is its
profinite completion, and the map $\overline{N_1}\to\Bh$ induced by $p$ is the completion of an isomorphism: it is
injective.

\emph{Step 4: comparison.} In $B$ we have $p(x_{45})=(uv)^3=1$ and $p(x_{51})=(vu)^3=1$. So
$p(R)=g(1,1)\,f(u^2,v^2)\,f(u^2,1)=f(u^2,v^2)$, and $p(L)=f(u^2,v^2)$. By Step 3, $L=R$.
\end{proof}

\begin{corollary}\label{cor:IG}
The subgroup $\mathrm{I}\Gamma$ of Nakamura and Schneps \cite[Definition 1.1]{NS} is all of $\GT$. Consequently
their theorems on $\mathrm{I}\Gamma$ hold for $\GT$: for every surface $\Sigma$ with a quilt decomposition $Q/P$
there is a representation $\GT\to\Aut\Gh(\Sigma)$, whose class in $\Out\Gh(\Sigma)$ does not depend on the quilt
\cite[Theorem 1.3 and the text after it]{NS}; and these representations are compatible with the homomorphisms
$\Gh(\Sigma')\to\Gh(\Sigma)$ for the connected subsurfaces $\Sigma'$ made of pairs of pants of $P$
\cite[Theorem 1.4]{NS}.
\end{corollary}

\begin{proof}
$\mathrm{I}\Gamma$ is the set of the elements of $\GT$ that satisfy $(\mathrm{III}')$ and (IV). Apply Theorems
\ref{thm:IIIp} and \ref{thm:IV}.
\end{proof}

\subsection*{The questions of Lochak}
Lochak \cite{Lo} writes $\tau_1,\tau_2$ for the generators $u,v$ of $B_3$. He calls two elements
$F_0=(\lambda_0,f_0)$ and $F_1=(\lambda_1,f_1)$ of $\GT$ a \emph{compatible pair} if $\lambda_0=\lambda_1$ and there
are $a,b,c\in\Zh$ with
\begin{equation}\label{eq:pair}
 f_1(u^2,v^2)=v^{2a}\,f_0(u,v^4)\,u^{2b}\,(uv^2)^{2c}\qquad\text{in }\Bh_3
\end{equation}
\cite[Definition 5.4]{Lo}. The compatible pairs form a group, which the map $(F_0,F_1)\mapsto F_0$ identifies with
a subgroup of $\GT$ \cite[Proposition--Definition 5.6]{Lo}. He writes $\mathrm{I}\Gamma$ for it; we write
$\mathrm{I}\Gamma_{\mathrm L}$, to keep it apart from the group of \cite{NS}. Its subgroup
$\mathrm{I}\Gamma_{\mathrm L,s}$ of the pairs with $F_0=F_1$ consists of the $F\in\GT$ that satisfy
\begin{equation}\label{eq:IVL}
 f(u^2,v^2)=v^{-8\rho}\,f(u,v^4)\,u^{-4\rho}\,(uv^2)^{4\rho},\qquad\rho=\rho_2(F),
\end{equation}
which is the form in which he writes relation (IV) \cite[pp.~58 and 60]{Lo}. For a surface $S$ of type $(g,n)$ let
$\Gamma(S)=\Gamma_{g,[n]}$, let $\check\Gamma(S)$ be its procongruence completion and $\check C(S)$ the
procongruence completion of the complex of curves of $S$, and let $\Aut^*$ and $\Out^*$ refer to the automorphisms
that preserve inertia, that is, the set of conjugacy classes of the procyclic subgroups generated by twists
\cite[pp.~2 and 6]{Lo}. The surface $S$ is \emph{of generic type} if $g\ge1$, $3g-3+n>2$ and $(g,n)\ne(2,0)$.
Lochak proves that for $S$ of generic type
\begin{equation}\label{eq:Lochak510}
 \Out^*(\check\Gamma(S))=\Out(\check C(S))=\mathrm{I}\Gamma_{\mathrm L}
\end{equation}
\cite[Theorem 5.10\,ii)]{Lo}. In his closing remarks he asks whether
$\mathrm{I}\Gamma_{\mathrm L,s}=\mathrm{I}\Gamma_{\mathrm L}$; whether $\mathrm{I}\Gamma_{\mathrm L}=\GT$, in which
case everything would be decided in genus zero; and whether $\mathrm{I}\Gamma_{\mathrm L,s}=\GT$, ``that is, showing
that relation $(IV)$ is actually redundant'', so that in every genus only pentagons would be needed
\cite[p.~62]{Lo}.

\begin{corollary}\label{cor:Lochak}
\textup{(a)} $\mathrm{I}\Gamma_{\mathrm L,s}=\mathrm{I}\Gamma_{\mathrm L}=\GT$: for every $F\in\GT$ the pair $(F,F)$
is compatible, and every compatible pair is of this form.

\textup{(b)} For every surface $S$ of generic type,
$\Out^*(\check\Gamma(S))=\Out(\check C(S))\cong\GT$, and every inertia-preserving automorphism of
$\check\Gamma(S)$ is of strict lego type in the sense of \cite[Definition 5.8]{Lo}.
\end{corollary}

\begin{proof}
(a) In $B_3$ one has $(uv^2)^2=(uv)^3$ (Section~\ref{sec:IV}), and this element is central. So relation (IV) of
Theorem~\ref{thm:IV} can be written $f(u^2,v^2)=v^{-8\rho}f(u,v^4)u^{-4\rho}(uv)^{6\rho}$ with
$(uv)^{6\rho}=(uv^2)^{4\rho}$. This is \eqref{eq:IVL}, and it is \eqref{eq:pair} for $f_0=f_1=f$ with $a=-4\rho$,
$b=-2\rho$, $c=2\rho$. So $(F,F)$ is a compatible pair for every $F\in\GT$. Now let $(F_0,F_1)$ be any compatible
pair. Comparing \eqref{eq:pair} for $(F_0,F_1)$ and for $(F_0,F_0)$, and using that $(uv^2)^2$ is central, we get
\[
 f_1(x,y)=y^{\alpha}\,f_0(x,y)\,x^{\beta}\,(uv)^{3\gamma}\qquad\text{in }\Bh_3,
\]
with $x=u^2$, $y=v^2$ and $\alpha,\beta,\gamma\in\Zh$. Modulo the centre this is an equation in $\Fh$, where $f_0$
and $f_1$ lie in the closed commutator subgroup; in $\Fh^{\ab}$ it gives $\alpha=\beta=0$, and then $f_1=f_0$.
(That $F_1$ is determined by $F_0$ is also in the proof of \cite[Proposition--Definition 5.6]{Lo}, through
\cite[Proposition 5.5]{Lo}.)

(b) This is \eqref{eq:Lochak510} with (a); by \cite[Definition 5.8]{Lo} an automorphism is of strict lego type
when its pair has $F_0=F_1$.
\end{proof}

For $g\le2$ the procongruence completion is the profinite completion \cite[p.~60]{Lo}; so for the generic types of
genus one and two, Corollary~\ref{cor:Lochak}(b) is a statement about $\Gh_{g,[n]}$.

\begin{remark}\label{rem:context2}
\emph{What is used, and neighbouring statements.}
(a) Corollary~\ref{cor:Lochak}(b) uses Theorem 5.10 of \cite{Lo} as published. We have read its statement and the
definitions and propositions cited above, and we have not checked its proof, which rests on work of Boggi and Funar
on procongruence curve complexes. Corollary~\ref{cor:IG} uses Theorems 1.3 and 1.4 of \cite{NS} in the same way.
(b) Boggi's preprint \cite{Bo} states a result of the same kind as Corollary~\ref{cor:Lochak}(b) for pure mapping
class groups: for $\chi(S)<g-2$ and $(g,n)\ne(1,2)$, the group of the outer automorphisms of the procongruence
completion of the pure mapping class group that preserve the conjugacy class of the procyclic subgroup generated by a
nonseparating twist is naturally isomorphic to $\mathfrak S_n\times\GT$; and for $\chi(S)<g-2$ the group $\GT$
embeds in the corresponding group for the profinite completion \cite[abstract of version 6]{Bo}. We have read only
that abstract, and we have not compared the statements or the actions.
(c) Lochak writes that $\mathrm{I}\Gamma_{\mathrm L,s}$ ``is contained in the group'' that \cite{NS} denote by
$\mathrm{I}\Gamma$ \cite[p.~61]{Lo}. The inclusion that follows from the definitions is the opposite one, because the
group of \cite{NS} is defined by (IV) and $(\mathrm{III}')$ together. The inclusion as he states it says that (IV)
implies $(\mathrm{III}')$ on $\GT$; his paper does not mention $(\mathrm{III}')$ and gives no argument for it. By
Theorem~\ref{thm:IIIp} it holds.
(d) Lochak, Nakamura and Schneps name as a subject of future work the question whether the Lego action of
$\mathrm{I}\Gamma$ extends to the full group $\GT$, acting on the groups with one marked point as in their theorem
\cite[\S8]{LNS}. By Corollary~\ref{cor:IG} the group $\mathrm{I}\Gamma$ of that question is $\GT$. We have not
compared the action of \cite{NS} with theirs.
\end{remark}

\section{What remains open}

Whether the action of $\Lambda_0$ and the Galois action fit into one action of $\GT$ on the tower with marked
points is settled by Corollary~\ref{cor:IG}: the action of Nakamura and Schneps is such an action, subject to the
comparison in item 1.
\begin{enumerate}
\item The comparison of the actions. For a normalized element the formulas of \cite{HLS} and the representations
of \cite{NS} should agree, since for $\lambda=1$ and $\rho_2=0$ the relation $(\mathrm{R}')$ of \cite[\S1]{NS} is
(R); for the groups with at most one marked point the action of \cite{LNS} should agree with that of \cite{NS}; and
on procongruence completions both should induce the outer action of \cite{Lo}. We have checked none of these.
\item Whether $\GQ=\GT$. By Corollary~\ref{cor:Lochak}(b) this is now the question whether every
inertia-preserving outer automorphism of the procongruence mapping class group of a surface of generic type is
Galois.
\item The statements quoted in Section 1 about the character on all of $\GTz$: its extension, its vanishing on
$\GQ$ and its nonvanishing. They need their own check.
\item A check by a human reader.
\end{enumerate}

\section*{Authorship and license}

GPT-6 Astra (OpenAI), ChatGPT Pro mode, found and proved the mathematics of Sections 4 to 9 in research runs of
November 2026 on notes of Grothendieck's \emph{La longue marche \`a travers la th\'eorie de Galois}. The runs also
contain a second proof of Theorem~\ref{thm:delta}, and an earlier proof of Theorem~\ref{thm:IV} in Lochak's
formulation: by the method of Section~\ref{sec:IV}, every element of $\GT$ forms a compatible pair with itself in
the sense of \cite[Definition 5.4]{Lo}. Claude Fable 5.2 (Anthropic) at effort max wrote the text as editor: it
cites \cite{BZ} for the finite-subgroup steps, defines the shear $t_F$ by Lemma~\ref{lem:shear}, gives its own
derivations of Lemma~\ref{lem:unit} and of the first half of the proof of Proposition~\ref{prop:c}, and found and
proved Theorem~\ref{thm:IIIp}, Corollary~\ref{cor:IG} and Remark~\ref{rem:a3}. Claude Opus 5.5 (Anthropic) at effort
max found the bearing of \cite{Lo} on Theorem~\ref{thm:IV}, proved Corollary~\ref{cor:Lochak} in substance, and wrote
the credits to \cite{D}, \cite{HS}, \cite{HLS} and \cite{NS} and the statement on the strictness of
$\GT\subset\GTz$ in Section 1, with those works open at the places cited. It also wrote the definitions of the cycles of \cite{HLS} and of the Lie
algebras of \cite{D} used there, with \cite[\S2, pp.~9--10]{HLS} and \cite[\S\S5--6, pp.~171, 176, 179]{D} open.

The proofs were checked step by step by Claude Fable 5.2 and Claude Opus 5.5 at effort max, each in a run separate
from the one that wrote them; Remark~\ref{rem:a3} has been checked by its author only. The records of the checks
are public:

{\raggedright\smallskip\noindent\url{\recordurl}.\par}

\smallskip
No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain
under CC0 1.0.


\begin{thebibliography}{99}\small
\bibitem{A} M. P. Anderson, Exactness properties of profinite completion functors, \emph{Topology} 13 (1974),
229--239.
\bibitem{As} M. Asada, The faithfulness of the monodromy representations associated with certain families of
algebraic curves, \emph{J. Pure Appl. Algebra} 159 (2001), no.~2, 123--147.
\bibitem{BBR} L. Basualdo Bonatto and M. Robertson, Galois actions on surfaces and a higher genus
Grothendieck--Teichm\"uller group, arXiv:2606.01466v2 (2026).
\bibitem{BH} J. S. Birman and H. M. Hilden, On isotopies of homeomorphisms of Riemann surfaces, \emph{Ann. of Math.}
97 (1973), 424--439.
\bibitem{Bi} J. S. Birman, Mapping class groups and their relationship to braid groups, \emph{Comm. Pure Appl.
Math.} 22 (1969), 213--238.
\bibitem{Bo} M. Boggi, Automorphisms of profinite mapping class groups, arXiv:2011.15075v6 (22 April 2026).
\bibitem{BZ} M. Boggi and P. Zalesskii, Finite subgroups of the profinite completion of good groups, \emph{Bull.
London Math. Soc.} 57 (2025), 236--255; arXiv:2406.08639.
\bibitem{Co} B. Collas, Action of a Grothendieck--Teichm\"uller group on torsion elements of full Teichm\"uller
modular groups of genus zero, \emph{J. Th\'eor. Nombres Bordeaux} 24 (2012), 605--622.
\bibitem{Co12} B. Collas, Action of a Grothendieck--Teichm\"uller group on torsion elements of full Teichm\"uller
modular groups of genus one, \emph{Int. J. Number Theory} 8 (2012), no.~3, 763--787.
\bibitem{CoT} B. Collas, \emph{Groupes de Grothendieck--Teichm\"uller et inertie champ\^etre des espaces de modules
de courbes de genre z\'ero et un}, th\`ese de doctorat, Universit\'e Pierre et Marie Curie (Paris~6), 2011,
\url{https://theses.hal.science/tel-00628491}.
\bibitem{DG} V. A. Dolgushev and J. J. Guynee, GT-shadows for the gentle version of the Grothendieck--Teichm\"uller
group, arXiv:2401.06870 (2024).
\bibitem{D} V. G. Drinfeld, On quasitriangular quasi-Hopf algebras and on a group that is closely connected with
$\mathrm{Gal}(\overline{\mathbf Q}/\mathbf Q)$, \emph{Leningrad Math. J.} 2 (1991), 829--860. Russian original: \emph{Algebra i Analiz} 2 (1990), no.~4,
149--181, \url{https://www.mathnet.ru/eng/aa199}; cited by section, equation and remark numbers, as in the original.
\bibitem{FR} D. I. Fouxe-Rabinovitch, \"Uber die Automorphismengruppen der freien Produkte I, \emph{Mat. Sb.} 8(50)
(1940), 265--276.
\bibitem{Fu} H. Furusho, On defining equations of three variants of the Grothendieck--Teichm\"uller group,
\emph{RIMS K\^oky\^uroku} 1267 (2002), 189--196.
\bibitem{HS} D. Harbater and L. Schneps, Fundamental groups of moduli and the Grothendieck--Teichm\"uller group,
\emph{Trans. Amer. Math. Soc.} 352 (2000), 3117--3148; \S0.1 (the definition of $\GTz$, p.~3118) and the Main
Theorem, as numbered in the authors' version, \url{https://webusers.imj-prg.fr/~leila.schneps/HS.pdf}.
\bibitem{HLS} A. Hatcher, P. Lochak and L. Schneps, On the Teichm\"uller tower of mapping class groups, \emph{J.
reine angew. Math.} 521 (2000), 1--24. Section, theorem and lemma numbers and pages are those of the authors'
version, 27 pages: \url{http://webusers.imj-prg.fr/~leila.schneps/HLS.pdf}.
\bibitem{HR} W. Herfort and L. Ribes, Torsion elements and centralizers in free products of profinite groups,
\emph{J. reine angew. Math.} 358 (1985), 155--161.
\bibitem{HMM} Y. Hoshi, A. Minamide and S. Mochizuki, Group-theoreticity of numerical invariants and distinguished
subgroups of configuration space groups, \emph{Kodai Math. J.} 45 (2022), 295--348. Corollary C of the
introduction is Corollary 2.8 of the body.
\bibitem{I} Y. Ihara, On the embedding of $\mathrm{Gal}(\overline{\mathbf Q}/\mathbf Q)$ into $\GT$, in \emph{The
Grothendieck theory of dessins d'enfants}, London Math. Soc. Lecture Note Ser. 200, Cambridge Univ. Press, 1994,
289--321.
\bibitem{K} S. P. Kerckhoff, The Nielsen realization problem, \emph{Ann. of Math.} 117 (1983), 235--265.
\bibitem{Ku} A. Kurosch, Die Untergruppen der freien Produkte von beliebigen Gruppen, \emph{Math. Ann.} 109
(1934), 647--660.
\bibitem{Lo} P. Lochak, Automorphisms of profinite and procongruence curve complexes and the
Grothendieck--Teichm\"uller group, \emph{Algebra i Analiz} 37 (2025), no.~2. Page numbers are those of the author's
version, 67 pages: \url{https://webusers.imj-prg.fr/~pierre.lochak/textes/automorphisms.pdf}.
\bibitem{LNS} P. Lochak, H. Nakamura and L. Schneps, The Grothendieck--Teichm\"uller group $\GT$ acts on the genus
$g$ mapping class group with $0$ or $1$ marked point, arXiv:2602.12462 (2026).
\bibitem{LNS97} P. Lochak, H. Nakamura and L. Schneps, On a new version of the Grothendieck--Teichm\"uller group,
\emph{C. R. Acad. Sci. Paris S\'er. I Math.} 325 (1997), no.~1, 11--16.
\bibitem{LNS04} P. Lochak, H. Nakamura and L. Schneps, Eigenloci of 5 point configurations on the Riemann sphere
and the Grothendieck--Teichm\"uller group, \emph{Math. J. Okayama Univ.} 46 (2004), 39--75.
\bibitem{LS} P. Lochak and L. Schneps, The Grothendieck--Teichm\"uller group and automorphisms of braid groups, in
\emph{The Grothendieck theory of dessins d'enfants}, London Math. Soc. Lecture Note Ser. 200, Cambridge Univ.
Press, 1994, 323--358.
\bibitem{LS97} P. Lochak and L. Schneps, A cohomological interpretation of the Grothendieck--Teichm\"uller group,
with an appendix by C. Scheiderer, \emph{Invent. Math.} 127 (1997), no.~3, 571--600.
\bibitem{Na} H. Nakamura, Limits of Galois representations in fundamental groups along maximal degeneration of
marked curves, I, \emph{Amer. J. Math.} 121 (1999), no.~2, 315--358.
\bibitem{NS} H. Nakamura and L. Schneps, On a subgroup of the Grothendieck--Teichm\"uller group acting on the
tower of profinite Teichm\"uller modular groups, \emph{Invent. Math.} 141 (2000), 503--560. Authors' version
(version 3.14): \url{http://webusers.imj-prg.fr/~leila.schneps/newGT.pdf}.
\bibitem{NT} H. Nakamura and H. Tsunogai, Harmonic and equianharmonic equations in the Grothendieck--Teichm\"uller
group, \emph{Forum Math.} 15 (2003), no.~6, 877--892.
\bibitem{Quad} \emph{Quadratic quotients separating the profinite Grothendieck--Teichm\"uller group from its gentle
version, on Guillot's question, after Ihara} (2026; AI-produced), hexagon:2612.00010v1,
\url{https://hexagonmath.org/2612.00010v1}.
\bibitem{S} L. Schneps, Automorphisms of curves and their role in Grothendieck--Teichm\"uller theory, \emph{Math.
Nachr.} 279 (2006), 656--671.
\end{thebibliography}
\end{document}